%% file: main.tex
\documentclass[runningheads,orivec]{llncs}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksdepth=2]{hyperref}
\usepackage{xurl}
\input{notation}

\spnewtheorem*{informaltheorem}{Informal recovery theorem}{\bfseries}{\itshape}
\hypersetup{pdftitle={A Subexponential Quantum Attack on RLWE over Arbitrary Cyclotomic Fields},pdfauthor={Jaehyung Kim}}
\begin{document}
\title{A Subexponential Quantum Attack on RLWE\texorpdfstring{\\}{ }over Arbitrary Cyclotomic Fields}
\titlerunning{Quantum RLWE Attack over Arbitrary Cyclotomic Fields}
\author{Jaehyung Kim}
\authorrunning{J. Kim}
\institute{Stanford University\\\email{jaehk@cs.stanford.edu}}
\maketitle
\begin{abstract}
We give a quantum algorithm for recovering arbitrary Ring-LWE secrets over cyclotomic fields and their subfields. Its running time is $\exp(O(\sqrt{n\log n}))$, up to polynomial factors in the input length, where $n$ is the ambient cyclotomic degree. The attack uses two scalar samples with bounded coefficient errors and a sufficiently large prime modulus. Its key ingredient is an exact canonical filtration algorithm at fixed module rank. A recursion on approximation quality replaces descent through a field tower, removing the smoothness restriction on the degree. The simultaneous qubit count is quasi-polynomial in $n$, up to polynomial factors in the input length.
\end{abstract}
\input{introduction}
\input{preliminaries}

\input{attack}
\input{recursion}

\input{construction}

\input{reconstruction}

\input{filtration}
\paragraph{AI disclosure.}
This work was developed with substantial assistance from OpenAI's Codex using GPT-6-family models, including GPT-6.3 Astra and GPT-6.2 Sol. The author posed the research problem, specified its scope and directed subsequent revisions. AI assistance included developing proof arguments and algorithmic constructions, drafting most of the manuscript, searching and comparing prior work, refining the modulus bounds, and performing computational and editorial checks. A separate AI-assisted effort generated and verified the Lean formalization using Anthropic's library and the author's earlier formalization for smooth-degree cyclotomics, with additional verification and minor formalization assistance from Gemini Neon. The formalization covers the main theorems end to end, including the RLWE recovery theorem with its sharper modulus estimates and the exact-filtration theorem with its probability and resource bounds.

\bibliographystyle{splncs04}
\bibliography{cryptobib-strings,cryptobib-entries,refer}
\appendix
\renewcommand{\theHsection}{appendix.\Alph{section}}
\input{binary}

\input{implementation}

\input{separation}
\end{document}

%% file: notation.tex
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\pp}{\mathfrak p}
\newcommand{\covol}{\operatorname{covol}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\sat}{\operatorname{sat}}
\newcommand{\dd}{\operatorname{deg}}
\newcommand{\proj}{\operatorname{pr}}
\newcommand{\pow}[1]{^{\otimes #1}}
\newcommand{\flag}{\mathrm{pow}}
\newcommand{\Sform}{\mathcal S}
\newcommand{\Ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\cost}{\mathcal T}
\newcommand{\ranktwo}{\mathsf{Plane}}
\newcommand{\prm}{\mathsf{Form}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Hom}{\operatorname{Hom}}

%% file: introduction.tex
\section{Introduction}

The arithmetic structure of a cyclotomic ring affects both the representation of Ring-LWE~\cite{EC:LyuPeiReg10} and the algorithms available to attack it. A pair of ring samples has a lattice embedding of module rank three, even though its integer rank grows with the field degree. This low module rank makes canonical filtration a useful route to recovery. The difficulty is to compute that filtration when the field does not decompose into extensions of small degree.

We address this difficulty with a quantum attack whose exponent is $n^{1/2+o(1)}$ for every cyclotomic degree $n$. The algorithm applies to the rings of integers of cyclotomic fields and all their subfields. It recovers an arbitrary secret from two scalar Ring-LWE samples, subject to a bound on the error coefficients and a polynomial lower threshold on the prime modulus. Its running time does not depend on the size of the largest prime factor of the degree.

\begin{informaltheorem}
Let $F\subseteq\Q(\zeta_M)$ and $n=\varphi(M)$. From two Ring-LWE samples over $\OO_F$ with independent uniform public multipliers, a quantum algorithm recovers the secret with constant probability, provided the error coefficients are bounded by $H$ in the specified integral basis and the prime modulus exceeds a polynomial threshold in $M$ and $H$. The worst-case running time is
\[
                  \exp(O(\sqrt{n\log n}))\poly(B),
\]
where $B$ is the input bit length. Simultaneous qubit use is quasi-polynomial in $n$ and polynomial in $B$. No smoothness assumption on $M$ or $n$ is required.
\end{informaltheorem}

Theorem~\ref{thm:main} in Section~\ref{sec:attack} gives the precise modulus conditions and success probability. The coefficient basis is defined in Section~\ref{sec:samples}. Throughout the paper, $K=\Q(\zeta_M)$ is the ambient field and $d=[F:\Q]$; the complexity bound uses $n=[K:\Q]$ even for a proper subfield. Classical memory is counted separately from simultaneous qubits.

To our knowledge, this is the first two-sample RLWE recovery algorithm with a fixed power saving in the exponent uniformly over arbitrary cyclotomic fields and their subfields, throughout the regime of Theorem~\ref{thm:main}. Here a fixed power saving means time $\exp(O(n^{1-\delta}))\poly(B)$ for some constant $\delta>0$; our bound permits every fixed $0<\delta<1/2$.

The principal change from earlier filtration attacks is the recursion parameter. Anthropic's power-of-two algorithm~\cite{Anthropic} and Kim's smooth-degree extension~\cite{Kim} descend through subfields. A relative extension of degree $b$ converts a rank-two query into one of rank $2b$, increasing the dimension used by the sampler. This becomes costly when the degree has a large prime factor. We instead improve the approximation quality of a plane routine over a single fixed field. The recovery uses Anthropic's embedding and filtration method in Kim's two-sample formulation; the new filtration algorithm supplies its uniform running-time bound.

\paragraph{Comparison.}
Table~\ref{tab:time} compares the same two-sample recovery problem under~\eqref{eq:modulus}. Each row combines the refined recovery reduction proved in Section~\ref{sec:attack} with the corresponding filtration algorithm: Anthropic's~\cite[Cor.~9.9]{Anthropic}, Kim's~\cite[Thm.~2]{Kim} or ours. Thus all three benefit from the sharper modulus bounds. We truncate expected-time algorithms to obtain worst-case time with constant success probability. Write $L=\log(2M)$ and $b=\max(2,P^+(n))$, where $P^+$ is the largest prime factor. Polynomial factors in $B$ are suppressed.
\begin{table}[!htb]
\caption{Filtration-based quantum time for two-sample Ring-LWE recovery with bounded coefficient errors and the modulus bounds~\eqref{eq:modulus}. The degree $n$ is always the ambient cyclotomic degree.}\label{tab:time}
\centering
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Algorithm & Sampling field & Time bound\\
\midrule
Anthropic~\cite[Cor.~9.9]{Anthropic} & $K$, $M$ a power of two & $\exp(O(L^2))$\\
Kim~\cite[Thm.~2]{Kim} & $F\subseteq K$ & $\exp(O((b^2L+b^4)^2))$\\
Theorem~\ref{thm:main} & $F\subseteq K$ & $\exp(O(\sqrt{n\log n}))$\\
\bottomrule
\end{tabular*}
\end{table}

Kim's bound remains smaller when $b$ is polylogarithmic in $n$. The new exponent is asymptotically smaller than $(b^2L+b^4)^2$ when $b/(n\log n)^{1/16}$ tends to infinity. For proper subfields $F\subsetneq K$, Appendix~D of~\cite{Kim} (Theorem~4) further refines $b$ to $\max(2,P^+(d))$. The running-time improvement therefore concerns fields whose degree has a large prime factor. The refined separation argument retains Kim's coefficient-error model and improves the sufficient modulus threshold $2^{20}M^4H^2$. The earlier quasi-polynomial quantum bounds already give a fixed power saving on their smooth-degree families; Theorem~\ref{thm:main} makes such a saving uniform over arbitrary cyclotomic conductors.

Recent classical bounds include $\exp(O(n/\sqrt{\log n}))$ from tensor contraction and $\exp(O(n/\log\log n))$ from Gaussian sampling, in their respective parameter regimes~\cite{Akshima,Smart,GHH,Youmans}. These establish $\exp(o(n))$ time, but reduce the linear exponent by logarithmic or iterated-logarithmic factors and do not give a fixed power saving. Section~\ref{sec:related} details their sample, modulus and error assumptions.

\subsection{Technical overview}

\paragraph{The recovery interface.}
For samples $(a_i,u_i=a_i s+e_i\bmod q)$, invertibility of $a_1$ gives the public relation $e_2-Ae_1\equiv b\bmod q$, where $A=a_2/a_1$ and $b=u_2-Au_1$. The module version of Kannan's embedding used by Anthropic~\cite[Def.~11.9 and Prop.~11.11]{Anthropic}, in the two-sample formulation of Kim~\cite[Thm.~1]{Kim}, encodes this relation in
\[
 X=\{(x,t,y)\in\OO_F^3:y-Ax\equiv bt\bmod q\}.
\]
The desired errors determine a module line generated by $(e_1,1,e_2)$. Its covolume is controlled by the error energy after weighting the middle coordinate. Every competing term with a nonzero middle coordinate has a kernel inside the homogeneous lattice $y-Ax\equiv0\bmod q$. A Gaussian-mass estimate makes that kernel too sparse to compete with the error line, with constant probability. The first canonical term is therefore the desired line, and its point with middle coordinate one determines the secret.

We sharpen the sufficient modulus threshold by estimating the mean-square error over the field embeddings. In the full cyclotomic field, a Fourier estimate bounds this average directly from the coefficient norm; for subfields, we also account for the trace and the specified basis change. These estimates and the separation proof are independent of the algorithm used to compute the filtration. The rest of the construction concerns that computation.

\paragraph{The rank-two problem.}
To compute the required filtration, work first over the real subfield $E=K^+$. A plane over its ring of integers $\OO$ has dimension two at each real embedding and integer rank $n$. Give it a metric $g$ of determinant one at every place. The degree of a line is the negative logarithm of its normalized covolume relative to $\OO$. Kim's one-field algorithm~\cite{Kim} requests either a line of degree above a cutoff $x$ or a positive $\OO$-valued form $h$ with
\[
                         g/3\preceq h\preceq A e^{2x}g.
\]
Here and below $A$ denotes the approximation factor of the plane routine. This is the computation that earlier algorithms implement by descending a field tower.

Ordinary block reduction supplies a starting routine with a subexponential factor $A$. The one-field bound on the tensor degree is polynomial in $A$~\cite[Eq.~(19)]{Kim}, so using this factor directly can give a subexponential sampling dimension. The sampler takes quasi-polynomial time in its dimension, which would lose the desired exponent. We first improve a promised routine: assuming every line has degree at most $x$, it need only return the form. After reducing $A$ to a polynomial, we remove the promise and use the resulting oracle to compute the filtration.

\paragraph{Improving the approximation factor.}
An integral positive form cannot be arbitrarily small on a nonzero lattice line. On an $m$-th tensor power, the length of $u^{\otimes m}$ is $\norm u^m$, so an integral form bounded by $s_m$ at unit powers bounds the degree of every line by $(\log s_m)/(2m)$. The invariant tensors of a plane have dimension $m+1$. Write $X=e^{2x}$ and $s_m=X^mS_m$. Multiplying forms from degrees $m-2$ and two gives $S_m$ of order $A^2S_{m-2}$. We instead obtain
\[
                       S_m\le P\,A^2S_{m-2}/\sqrt m,
\]
where $P$ is polynomial in $n$ and in the logarithm of the largest degree $D$. Iterating over even $m$ and taking $m$-th roots gives a factor of order $A/m^{1/4}$ up to these losses. A sequence of square roots returns to degree one. Taking $D$ a sufficiently large polynomial in $n$ improves $A$ by a factor at least $n$, even when the initial $A$ is subexponential.

\paragraph{The saving in a tensor step.}
Anthropic's improvement step~\cite[Sec.~22]{Anthropic} constructs an integral quadratic form $q$ that vanishes on pure powers and becomes positive after adding a small multiple of the square of one integral functional $\chi$. These two objects have different rounding costs. The square of $\chi$ costs about $A^2X^mS_{m-2}$, the full product scale. A symmetric biform on binary vectors $u,v$ vanishing when $u=v$ is divisible by $(u_1v_2-u_2v_1)^2$. Polarization localizes the operator estimate to nearly parallel vectors. At angle of order $1/\sqrt m$, the squared determinant contributes a factor of order $1/m$, letting us round $q$ at scale $X^mS_{m-2}/m$.

The correction to $q$ need not be integral. We replace it using the old plane routine on the metric
\[
                           w(a-tb)^2+b^2/w.
\]
An auxiliary Gaussian sample supplies the first coordinate and the shear $t$, and $\chi$ supplies the second coordinate. Up to polynomial and logarithmic losses, the cost after dividing by $X^m$ is
\[
                   A\left(\frac{w}{m}+\frac{A^2}{w}\right)S_{m-2}.
\]
Choosing $w$ near $A\sqrt m$ balances the two costs. We prove that the new plane satisfies the promise with good probability by smoothing the random shear at width about $1/w$. Rounding the shear modulo $\OO$ bounds the description length of recursive requests independently of the original lattice. The plane cutoff in this step is independent of $A$.

\paragraph{Completing the attack.}
Once $A$ is polynomial, continuing to higher powers estimates the largest line degree to additive error $O(1/n)$. At a small split prime, impose a candidate direction modulo one prime ideal. The correct direction keeps the dense line, while a wrong one decreases its degree by at least the logarithm of the residue-field size divided by $[E:\Q]$. Lifting the direction one digit at a time recovers the line and gives a complete plane oracle. The one-field reduction and finite-index modifications then recover every term of the required filtration. Reading the point above $t=1$ completes the RLWE attack.

Ordinary reduction with block size $k$ gives $\log A=O(\log n+(n/k)\log(2k))$ in time $2^{O(k)}$ up to the integral-lattice operations. Each improvement uses $n^{O(1)}$ calls to the preceding routine, and there are $O(1+\log A/\log n)$ levels. The total number of calls is polynomial in $nA$. Balancing $k$ with $(n/k)\log(2k)$ gives the running time in Theorem~\ref{thm:main}.

\subsection{Related work}\label{sec:related}

Anthropic~\cite{Anthropic} introduced the integral-lattice sampler and filtration machinery underlying their quantum attacks on ring and module lattices. Their use of a module embedding and recovery from the first canonical term~\cite[Def.~11.9 and Prop.~11.11]{Anthropic} also underlie the recovery step here. Kim~\cite{Kim} established the one-field reduction over real cyclotomic subfields and a recursion through smooth-degree field towers, together with the two-sample scalar recovery theorem. We use this two-sample formulation and its coefficient basis, and sharpen its modulus threshold by estimating mean-square errors and refining the ideal-mass parameters. Our main contribution is the subexponential implementation for arbitrary cyclotomic degree: recursion on the plane approximation factor, an improvement estimate uniform in that factor, and conversion of promised forms to a complete plane oracle. The tensor construction follows Anthropic's majorized forms, tensor improvement and square-root descent. We give the binary tensor estimates separately to track the dependence on the approximation factor.

Boolean tensor contraction gives a different route to subexponential RLWE attacks. Akshima et al.~\cite[App.~C]{Akshima} derive classical Ring-LWE and Module-LWE algorithms conditional on the contraction theorem in OpenAI's proposed refutation of the Exponential Time Hypothesis~\cite[Thm.~D.1]{OpenAIETH}. Their Theorem~8 applies to every degree-$n$ polynomial over a fixed prime field, hence includes arbitrary cyclotomic polynomials: for fixed module rank and independent error coefficients with a fixed nonconstant law having a unique most likely value, it recovers an arbitrary secret from a constant number of ring samples in time $2^{O(n/\sqrt{\log n})}$ and polynomial space. Their Theorem~9 gives the same bounds for conductors with bounded prime factors, completely splitting polynomially large prime moduli, and constant-size secret and error alphabets. They also credit Olejnik's earlier sketch of the quotient-ring approach~\cite[Sec.~1.5]{Akshima}.

Smart's exposition~\cite{Smart} develops the tensor-contraction attack for power-of-two cyclotomic rings and moduli $q=2^t$. Its Proposition~10.1 eliminates an arbitrary secret from two samples, conditional on the first multiplier being a unit. For errors in an interval of $W$ integers and $D=2^{1+2\lceil\log_2 W\rceil}$ dividing $q$, it recovers the error pair with probability at least $1-2^{-n}$ over the remaining multiplier. Assuming the contraction theorem, the time is $2^{O(nr/\sqrt{\log(nr)})}$ with polynomial space, where $r=\log_2D$; this is subexponential in $n$ when $\log W=o(\sqrt{\log n})$. Its extension of arithmetic encodings to other defining polynomials still requires corresponding recovery estimates. These tensor-contraction results establish prior subexponential attacks, with parameter restrictions different from Theorem~\ref{thm:main}.

Gaussian sampling yields another family of classical subexponential attacks. Gao, Han and Hu~\cite{GHH} obtain short-secret recovery for structured families with polynomial moduli and polylogarithmic coefficient scales, in expected time and space $2^{(1/2+o(1))n/\ln\ln n}$. Youmans~\cite{Youmans} gives decision and search Module-LWE algorithms over power-of-two cyclotomic rings, for arbitrary secrets and every residue degree of the prime modulus, under an explicit gap between the modulus and noise scales. For fixed module ranks these use a constant number of ring samples and time and space $2^{O(n/\ln\ln n)}$ in the stated regimes. Here $n$ denotes the secret dimension; fixed module rank makes it proportional to the ring degree.

Earlier attacks already address restricted error regimes. Arora and Ge~\cite{ICALP:AroGe11} give a subexponential algorithm for ordinary LWE with sufficiently small Gaussian errors and sufficiently many independent samples. Chen, Lauter and Stange~\cite{CLS} exploit nonuniform finite-field images of narrow RLWE errors, giving search attacks on vulnerable cyclotomic subfields and decision attacks on prime cyclotomic rings under additional modulus and error restrictions. Such distributional conditions differ from our recovery guarantee for bounded coefficient errors. Table~\ref{tab:time} isolates the filtration-based bounds that apply to the common two-sample problem.

Combining classical lattice algorithms with quantum subroutines has precedents in lattice cryptanalysis. Laarhoven, Mosca and van de Pol~\cite{DCC:LaaMosvdP15} accelerate lattice sieving with quantum search, while G\"opfert, van Vredendaal and Wunderer~\cite{PQCRYPTO:GopvVrWun17} combine lattice reduction with quantum search in a hybrid LWE attack. Here classical block reduction supplies the initial approximation factor, and recursion using the quantum integral-lattice sampler improves it. The block size balances the classical reduction cost against the number of recursive calls; the uniform improvement estimate makes this balance possible.

The tradeoff between approximation and block size underlies slide reduction~\cite{STOC:GamNgu08,C:ALNS20}. Over number fields, Lee et al.~\cite{AC:LPSW19} reduced short-vector approximation to rank-two queries and proposed a heuristic quantum algorithm for those queries using a field-dependent closest-vector oracle. Kirchner, Espitau and Fouque~\cite{C:KirEspFou20} exploited cyclotomic towers and rank-two structure for fast reduction with a heuristic analysis. De Micheli et al.~\cite{C:DMPT23} gave reductions between general and free modules, including an application to module-LLL. Our plane queries return an integral form or a degree witness; ordinary short-vector approximation supplies the starting routine.

Stuhler applied semistability to lattice reduction~\cite{Stuhler}. Grayson developed its canonical filtration theory~\cite{Grayson}. For ordinary Euclidean lattices, Dadush gave a randomized single-exponential algorithm for an approximately stable filtration~\cite[full version, Thm.~6.4]{STOC:Dadush19}. Here the recovery step uses an exact module term. The supporting filtration theorem computes all terms at fixed rank, including those at arbitrarily small slope gaps.

\paragraph{Organization.}
Section~\ref{sec:pre} fixes the sample coordinates and lattice conventions. Section~\ref{sec:attack} gives the recovery algorithm and reduces Theorem~\ref{thm:main} to the filtration theorem. Sections~\ref{sec:gain} and~\ref{sec:step} construct and analyze the improved plane routine. Section~\ref{sec:complete} removes its promise and computes the filtration needed by the attack. The appendices give the binary tensor estimates, arithmetic bounds and sample-separation estimate.

%% file: preliminaries.tex
\section{Preliminaries}\label{sec:pre}
Let $M\ge3$, $K=\Q(\zeta_M)$, $R=\Z[\zeta_M]$, $n=\varphi(M)$, $E=K^+$, $N=n/2$, and $\OO=R\cap E$. The house of a field element is the maximum absolute value of its conjugates. We write $\Nm$ for the absolute ideal norm and use natural logarithms. Since $M\le 2n^2$ by the product formula for $\varphi$, polynomial factors in $M$ are polynomial in $n$.

\paragraph{The samples and their coordinates.}\label{sec:samples}
Let $F\subseteq K$, $d=[F:\Q]$, and $s\in\OO_F/q\OO_F$. The attack takes two samples $(a_i,u_i=a_i s+e_i\bmod q)$ with independent uniform $a_i$. To specify the coefficient errors, use the integral basis of Kim~\cite[Sec.~2.1]{Kim}, constructed as follows. Keep the first $d$ independent elements among $\Tr_{K/F}(\zeta_M^i)$, $0\le i<n$, in increasing order of $i$. These elements span $F$ because the trace map is onto. Their house is at most $n/d$. In these coordinates $\OO_F$ contains $\Z^d$, so the inverse of its upper triangular column Hermite basis is integral. The positive diagonal entries of the basis are at most one, as are the absolute values of the reduced entries above them. Thus each basis element has house at most $n\le M$. Compute the ring by the integer fixed space in $R$ before taking Hermite form. For $F=K$ this procedure keeps the power basis.

The sample model fixes $s$ without a size restriction and bounds the error coefficients in these coordinates. Write $\tau_F=\Tr_{F/\Q}/d$.

\begin{lemma}[Mean-square coefficient bounds]\label{lem:error-energy}
If $e\in\OO_F$ has coefficients of absolute value at most $H$ in the specified basis, then $\tau_F(\bar e e)\le MndH^2$. For $F=K$ this improves to $MH^2$, and for $F=K$ with $M$ a power of two it improves to $nH^2$.
\end{lemma}
\begin{proof}
For $z=\sum_{j=0}^{n-1}v_j\zeta_M^j$ with $v_j\in\Q$, summing over all $M$-th roots rather than only the primitive ones gives
\begin{equation}\label{eq:fourier-error}
 \tau_K(\bar z z)
 \le\frac1n\sum_{a=0}^{M-1}\left|\sum_{j=0}^{n-1}v_j\zeta_M^{aj}\right|^2
 =\frac Mn\sum_{j=0}^{n-1}|v_j|^2.
\end{equation}
The last equality is Fourier orthogonality, since the exponents are distinct modulo $M$. For $F=K$ this proves the bound $MH^2$. If $M=2n$ is a power of two, the power basis is orthonormal for the averaged trace metric, giving $\tau_K(\bar e e)=\sum_j|e_j|^2\le nH^2$.

For a proper subfield, let $t_i=\Tr_{K/F}(\zeta_M^{r_i})$ be the $d$ selected trace generators. The Hermite-coordinate entries of the integral basis have absolute value at most one. Hence $e=\sum_i v_i t_i=\Tr_{K/F}(z)$ for $z=\sum_i v_i\zeta_M^{r_i}$ with $|v_i|\le dH$ and $\sum_i|v_i|^2\le d^3H^2$. Trace is a sum of $n/d$ isometries of the averaged trace metric, so Cauchy--Schwarz and~\eqref{eq:fourier-error} give
\[
 \tau_F(\bar e e)=\tau_K(\bar e e)
 \le (n/d)^2\tau_K(\bar z z)
 \le (n/d)^2(M/n)d^3H^2=MndH^2.
\]
\qed
\end{proof}

\paragraph{Lattices and degrees.}
For a subfield $F$ of $K$ put $d=[F:\Q]$ and write $\tau_F=\Tr_{F/\Q}/d$. A lattice $U$ over $\OO_F$ is a full finitely generated $\OO_F$-submodule of $F^r$ with an $F$-valued Hermitian form $h(x,y)=\bar x^t H y$, positive definite at every embedding. Over a real field the form is symmetric. Write $h(x)=h(x,x)$, also for real symmetric forms, and use the bilinear extension when testing a real form on complex vectors. The underlying Euclidean inner product is $\tau_F h$. A submodule $W$ is saturated if $W=U\cap FW$. Equivalently, $U/W$ is torsion-free. We give submodules the induced metric and quotients the orthogonal projection metric. The covolume is the square root of the Gram determinant in an integer basis in the lattice's own span.

Put $c_F=\covol(\OO_F)^{1/d}$ for the metric $\tau_F(\bar x y)$. We use the degree and slope
\[
 \dd U=r\log c_F-\frac1d\log\covol(U),\qquad
 \mu(U)=\dd U/r\quad(r>0).
\]
For $r>0$ write $\nu(U)=e^{-\mu(U)}=\covol(U)^{1/(dr)}/c_F$ for its normalized covolume relative to $\OO_F$. Thus a smaller $\nu$ means a denser module. The zero module has degree zero. Lattices over a Dedekind domain are projective. In a pseudo-basis $U=\bigoplus_{i=1}^r\mathfrak a_i b_i$, with fractional ideals $\mathfrak a_i$ and local Gram matrices $H_v$ in the $b_i$, we have
\begin{equation}\label{eq:degree}
 \dd U=-\frac1d\sum_i\log\Nm\mathfrak a_i-\frac1{2d}\sum_{v:F\to\C}\log\det H_v .
\end{equation}
Indeed, the ideals change volume by their norms, by clearing denominators and taking indices. Each pair of complex embeddings contributes one determinant to the real volume. Degrees add in saturated exact sequences by orthogonal projection. A finite index $I$ decreases degree by $(\log I)/d$. The determinant line has the degree of the module. Degrees of lines add under tensor product and change sign under duality.

A nonzero lattice is semistable if no nonzero saturated submodule has larger slope. Its canonical filtration is the chain
\[
 0=U_0\subsetneq U_1\subsetneq\cdots\subsetneq U_t=U
\]
of saturated submodules with semistable successive quotients of strictly decreasing slopes. Let $P_U$ be the upper concave envelope of $(\rk W,\dd W)$ over the saturated submodules, including $0$ and $U$.

\begin{lemma}\label{lem:polygon}
The canonical filtration exists and is unique. Its terms are precisely the submodules at the vertices of $P_U$, one at each vertex.
\end{lemma}
\begin{proof}
At each rank a maximum exists by discreteness of the nonzero integer exterior lattice vectors. For saturated $Y,Z$ we have
\[
 \dd(Y\cap Z)+\dd\sat(Y+Z)\ge\dd Y+\dd Z.
\]
Indeed the image of $Y/(Y\cap Z)$ under projection modulo $Z$ has no larger volume, and saturation can only increase degree. Thus a maximizer of $\dd W-a\rk W$ is unique at a strict supporting vertex, since the intersection and saturated sum would both maximize. For two supporting slopes $a>b$ the first maximizer is contained in the second, by comparing the first with the intersection and the second with the sum and adding. This gives the vertex chain. Any destabilizing submodule of a successive quotient would lift above a polygon edge. Conversely, intersect a submodule with any chain having the required properties. Its successive images in the chain quotients have degrees at least those of the induced quotients, by contraction. Semistability bounds their degrees by their ranks times the respective slopes. Filling ranks in decreasing slope order gives exactly the chain polygon as an upper bound. Since the chain attains its corners, it is the vertex chain.\qed
\end{proof}

\paragraph{Two algorithmic inputs.}
We use the following results on ordinary integral lattices from Anthropic~\cite[Thm.~1.4(a), Cor.~1.5 and Lem.~9.6]{Anthropic}. For a free abelian group $L$ of rank $b$ with positive definite integral form $B_{\Z}$, we can find $b$ independent integer functionals of dual length at most $12b$. Also, for rational $S>0$ and rational center $c$, we can sample an integer functional $f$ within statistical distance $\epsilon\in\{1/8,1/4\}$ of the distribution
\begin{equation}\label{eq:sampler}
 \Pr[f]\ \propto\ \exp(-\pi S^{-1}(f-c)),\qquad
 \tr(S^{-1}B_{\Z})\le 1/(4\log(2/\epsilon)).
\end{equation}
The trace inequality is a sufficient condition. The expected time including preprocessing and the qubit bound are $\exp(O(\log^2(2b)))\poly(\beta)$ for input length $\beta$. We use fresh preprocessing so the guarantee is conditional on the preceding history. The first algorithm is zero error. For sampling we check the properties needed of the result.

To compute the filtration used in recovery, our second input is Kim's reduction from certified polygon approximation to plane queries over one real field~\cite[Prop.~1]{Kim}. We state its precise specialization in Section~\ref{sec:final}. Here we specify the task it asks us to solve. All matrix inequalities over $E$ hold at every real place. An integral form on an $\OO$-module is a symmetric bilinear form taking values in $\OO$.

\begin{definition}[Plane query]\label{def:plane}
On $\OO^2$ with a positive metric $g$ of determinant one and cutoff $\kappa\ge0$, $\ranktwo(A)$ requests either a saturated line of degree $>\kappa$ or a positive integral form $h$ satisfying
\begin{equation}\label{eq:plane}
                  g/3\preceq h\preceq A e^{2\kappa}g.
\end{equation}
The cutoff is specified by the rational number $e^{2\kappa}$.
\end{definition}

Our recursion first solves a promise problem. Allowing projective planes and nonpositive degree here will let us change the lattice at one prime in Section~\ref{sec:recover}.

\begin{definition}[Promised form]\label{def:weak}
Let $V$ be a projective $\OO$-lattice of rank two with metric $g$ and $\dd V\le0$. For rational $X\ge1$, the promise is that every line has degree at most $x=\frac12\log X$. The task $\prm(A)$ is to return a positive integral form $h$ with
\begin{equation}\label{eq:weak}
                     g/3\preceq h\preceq AXg.
\end{equation}
The routine must halt on all inputs and may report failure. It succeeds with probability at least $3/4$ under the promise and checks~\eqref{eq:weak} on every input.
\end{definition}

We write $\cost(n,\beta)=\exp(O(\log^2 n))\poly(\beta)$ for the cost of a polynomial number of calls to the integral-lattice algorithms in dimension polynomial in $n$, with input lengths polynomial in $n,\beta$. The parameter $\beta$ always denotes the written length at the indicated call.

%% file: attack.tex
\section{Recovering the RLWE secret}\label{sec:attack}

We first describe how to recover the secret from one exact canonical filtration. We use Anthropic's module embedding and canonical-filtration recovery method~\cite[Def.~11.9 and Prop.~11.11]{Anthropic}, in Kim's two-sample formulation over cyclotomic subfields~\cite[Thm.~1]{Kim}, with the sharper error and separation estimates proved here. The lattice has module rank three, so a fixed-rank filtration algorithm suffices. We state the algorithmic ingredient in its general form, and prove it in Section~\ref{sec:complete}.

\paragraph{Recovery guarantee.}
Write $K=\Q(\zeta_M)$, $n=\varphi(M)$, $F\subseteq K$, and $d=[F:\Q]$, with $M\ge3$. We use the integral basis of $\OO_F$ specified in Section~\ref{sec:samples}; for $F=K$ it is the power basis. The coefficient bound below refers to this basis. Put $\gamma_d=2^{\lceil8/d\rceil}$, so $\gamma_d=2$ for $d\ge8$.

\begin{theorem}[Recovery of scalar Ring-LWE]\label{thm:main}
Fix an integer $H\ge1$, a prime $q$ satisfying
\begin{equation}\label{eq:modulus}
q\ge
\begin{cases}
 \max\{8\gamma_n^2 nH^2,\,4n^2\}, & F=K,\ M\text{ a power of two},\\
 \max\{8\gamma_n^2 MH^2,\,4M^2\}, & F=K\text{ otherwise},\\
 \max\{8\gamma_d^2 MndH^2,\,4M^2\}, & F\subsetneq K,
\end{cases}
\end{equation}
and a secret $s\in\OO_F/q\OO_F$. Given two samples
\[
 (a_i,u_i=a_i s+e_i\bmod q),\qquad i=1,2,
\]
with independent uniform $a_i\in\OO_F/q\OO_F$ and error coefficients of absolute value at most $H$, a quantum algorithm recovers $s$ with probability at least
\[
                  (1-d/q)(15/16)(2/3).
\]
Its worst-case time is
\[
                 \exp(O(\sqrt{n\log n}))\poly(B),
\]
and it uses at most $\exp(O(\log^2 n))\poly(B)$ simultaneous qubits. Here $B$ is the total binary length of the field description, $q$, $H$, and the samples.
\end{theorem}

The probability is over the public multipliers and the algorithm's randomness. The secret is arbitrary. The field description gives $M$ and generators of the subgroup fixing $F$, and field elements are written in the ambient power basis of $K$. The time bound uses the ambient degree $n$, also when $F$ is a proper subfield. Classical memory is counted separately from simultaneous qubits.

The errors may be arbitrary within the coefficient bounds. We obtain~\eqref{eq:modulus} from mean-square error estimates and Gaussian-mass bounds for ideals; the filtration algorithm itself imposes no modulus condition.

\begin{theorem}[Exact filtration at fixed rank]\label{thm:filtration}
Fix a rank bound $r_0$. Let $F\subseteq K$ and $1\le r\le r_0$. Given an integer basis of a full $\OO_F$-lattice $U\subset F^r$ and a Hermitian matrix $H$ over $F$ positive definite at every embedding, a quantum algorithm computes the exact canonical filtration in worst-case time
\[
           \exp\!\bigl(O(\sqrt{n\log n})\bigr)\poly(B)
\]
using at most $\exp(O(\log^2 n))\poly(B)$ simultaneous qubits. It outputs integer generators of the terms in the supplied basis with probability at least $2/3$ on each input and otherwise reports failure.
\end{theorem}

Here $\OO_F$ is the ring of integers of $F$. The total binary length $B$ includes $M$, generators of the subgroup fixing $F$ and the rational coordinates in the power basis of $K$. The metric is the normalized trace of $\bar x^t H y$. The constants may depend on $r_0$. In particular they are absolute for ranks at most three. There is no restriction on the determinant or the separation between successive slopes. The qubit bound counts classical memory separately.

We have verified both Theorem~\ref{thm:main} and Theorem~\ref{thm:filtration} end to end in Lean~4, including the modulus conditions, success probabilities, and running-time and qubit bounds; the formalization is available at \url{https://github.com/jaehyungkim0/Lean}.

\paragraph{The recovery algorithm.}
Given the two samples of Theorem~\ref{thm:main}, let $U=nH^2$, $MH^2$ or $MndH^2$, respectively, in the three cases of~\eqref{eq:modulus}. Lemma~\ref{lem:error-energy} bounds both $\tau_F(\bar e_i e_i)$ by $U$. Carry out the following steps.
\begin{enumerate}
\item Test whether $a_1$ is a unit in $\OO_F/q\OO_F$. If it is, compute $A=a_2/a_1$ and $b=u_2-Au_1$; otherwise report failure.
\item Construct
\[
 X=\{(x,t,y)\in\OO_F^3:y-Ax\equiv bt\bmod q\},
 \qquad w^2=2U,
\]
with local squared norm $|x|^2+w^2|t|^2+|y|^2$. Compute its canonical filtration using Theorem~\ref{thm:filtration}.
\item If the computation completes, take its first nonzero term $W$. Test whether $W$ has module rank one and its middle-coordinate map is an isomorphism onto $\OO_F$. If so, find the unique $(x,1,y)\in W$ and return $a_1^{-1}(u_1-x)\bmod q$; otherwise report failure.
\end{enumerate}

The unit test, lattice construction and readout use integer linear algebra. A rank-one term $W$ has integer rank $d$, so its middle-coordinate map is an isomorphism if it is onto $\OO_F$: its kernel is torsion-free of rank zero. Solving the resulting integer equations gives the point above one. The filtration routine returns only the exact chain or failure. Recovering the true secret also requires the sample-separation event proved below.

\begin{proof}[of Theorem~\ref{thm:main}]
Except with probability at most $d/q$, $a_1$ is a unit modulo $q$, by a union bound over the prime ideals above $q$. Conditional on this, $A=a_2/a_1$ is uniform. The unknown vector $z=(e_1,1,e_2)$ belongs to the lattice $X$ of step 2. By~\eqref{eq:degree}, the geometric--arithmetic mean inequality and Lemma~\ref{lem:error-energy}, its normalized covolume $a=\nu(\OO_F z)$ satisfies
\[
 w^2\le a^2
 =\left(\prod_\sigma\bigl(w^2+|\sigma(e_1)|^2+|\sigma(e_2)|^2\bigr)\right)^{1/d}
 \le w^2+\tau_F(\bar e_1e_1+\bar e_2e_2)\le2w^2.
\]

The kernel of the middle coordinate is the graph lattice of $A$ modulo $q$. Apply Lemma~\ref{lem:separation} in Appendix~\ref{app:rlwe}, with $D=M$ except that $D=n$ when $F=K$ and $M$ is a power of two. These numbers bound the root discriminant; in the latter case the discriminant of $X^n+1$ has absolute value $n^n$. The bounds~\eqref{eq:modulus} give $q\ge4D^2$, $q\ge d+1$ and $2w\le\sqrt q/\gamma_d$. Since $\gamma_d^d\ge256$, the lemma shows that every nonzero submodule of this kernel has $\nu>2w$, except with probability at most $(9/4)(2e+1)\gamma_d^{-d}<1/16$.

On this separation event, take the canonical term $W$ through all quotients with $\nu\le a$. It contains $\OO_F z$ since otherwise the image of that line in $X/W$ would have $\nu\le a$ by contraction. The middle coordinate is therefore onto. If its kernel $Y$ in $W$ has rank $j>0$, degree additivity and the weight $w$ give $\nu(Y)^j w\le a^{j+1}$, so $\nu(Y)\le a^2/w\le2w$, a contradiction. Hence $W=\OO_F z$ is the first nonzero term. Its unique point above one is $z$, and step 3 returns $s=a_1^{-1}(u_1-e_1)\bmod q$.

Theorem~\ref{thm:filtration} completes with probability at least $2/3$ on each such input. Multiplying the unit probability, the conditional separation probability and the completion probability gives $(1-d/q)(15/16)(2/3)$. The lattice has module rank three, and its integer basis and Gram matrix have bit length polynomial in $n$ and $B$. Constructing them and reading the fiber above one use polynomial-time integer linear algebra. Thus Theorem~\ref{thm:filtration} gives the time and qubit bounds in Theorem~\ref{thm:main}.\qed
\end{proof}

The remainder of the paper constructs the filtration algorithm needed in step 2. Its main task is to answer rank-two queries over the fixed real field $K^+$. Sections~\ref{sec:gain} and~\ref{sec:step} improve a promised form routine to polynomial quality. Section~\ref{sec:complete} recovers the missing line answers and assembles the exact filtration. The sample-separation argument is independent of this construction and is proved in Appendix~\ref{app:rlwe}.

%% file: recursion.tex
\section{Improving the approximation factor}\label{sec:gain}

We construct the plane routine that will supply the filtration in the RLWE attack. We first give the recursion, isolating the estimate that makes it work. We will only use tensor degrees $m\le D$ for a polynomially bounded power of two $D$. In the plane constructions below put
\[
             p=2n\lceil\log_2(2D)\rceil.
\]
Factors denoted by $p^{O(1)}$ have absolute exponents independent of the polynomial chosen for $D$. Keeping the dependence on $D$ logarithmic in the ascending steps is important.

\subsection{Forms on powers of a plane}

Let $L_m=(V\pow m)^{\mathfrak S_m}$ denote the tensors invariant under permutation of the factors, with metric $T_m$ induced by $g\pow m$. Put $L_0=\OO$. In a basis of the plane, $L_m$ has one basis vector for each of the $m+1$ multiplicities of the first basis vector, obtained by summing the distinct elementary tensors with that multiplicity. We use the same convention locally for a projective module. A \emph{unit power} at a real place $v$ is $z=u\pow m$ with $u\in\C^2$ and $g_v(u,\bar u)=1$. The complex vectors are used even though the underlying field is real.

An upper bound on a form at unit powers controls its restriction to every line. To round functionals, we need a single covariance that gives small errors at all these powers. We use Anthropic's majorized forms~\cite[Def.~17.1]{Anthropic}. A form of \emph{scale} $s$ on $L_m$ consists of an integral positive definite form $\phi$ and a positive metric $G$ over $E$, called its majorizer, such that
\begin{equation}\label{eq:maj}
       \tr(G_v^{-1}\phi_v)\le1,\qquad
       G_v(z,\bar z)\le s\quad\text{at every unit power }z.
\end{equation}
In particular $\phi\preceq G$. For a line $Y\subset V$ the restriction to $Y\pow m$ is a nonzero integral pairing. Taking norms in~\eqref{eq:degree} gives
\begin{equation}\label{eq:weakduality}
                      2m\dd Y\le\log s .
\end{equation}
Indeed if $Y=\mathfrak a y$, the value at $y\pow m$ is totally positive in $\mathfrak a^{-2m}$. This also proves the bound on any projective line. We allow tensoring $L_m$ by a metrized line, using unit generators of the line locally. Tensor products multiply scales, including after restriction along $L_{i+j}\subset L_i\otimes L_j$. The trace multiplies on the full product and decreases on restriction, as is seen in orthonormal coordinates for the majorizers.

\begin{lemma}[Two operations on powers]\label{lem:ops}
There is an absolute constant $C$ with the following properties. Assume $\dd V\le0$ and $A\ge1$.
\begin{enumerate}
\item \emph{Ascent.} Let $4\le m\le D$ be even. Suppose we have forms of scales $X^i S_i$ on $L_i$ for even $0\le i<m$, where
\[
 S_0=1,\quad S_2=4A^2,\quad S_{m-2}\ge m,\quad
 \frac{S_{m-a}}{S_{m-2}}\le e^{-(a-2)/(1000n)}
\]
for even $2\le a\le m$. Under the promise of Definition~\ref{def:weak}, using $\prm(A)$ on free planes, we can compute a form on $L_m$ of scale at most
\begin{equation}\label{eq:ascent}
                  X^m\,p^C A^2 S_{m-2}/\sqrt m .
\end{equation}
\item \emph{Descent.} If $1\le l\le D/2$ and we have forms of scale at most $H\ge1$ on each $L_{2(l-a)}$ for even $0\le a\le l$, we can compute a form on $L_l$ of scale at most
\begin{equation}\label{eq:root}
                       p^C(l+1)^C\sqrt H.
\end{equation}
Its integral form dominates $T_l/3$.
\end{enumerate}
The expected cost per operation under the stated hypotheses, excluding calls to $\prm(A)$, is $\cost(n,\beta)$ for polynomial $D$. Ascent uses an expected constant number of such calls. Apart from the field, their input lengths are bounded by a fixed polynomial in $n,\log D,\log(2A)$, independent of $X$ and $V$. The logarithms of the supplied scales count towards $\beta$.
\end{lemma}

Section~\ref{sec:step} proves the lemma. The product scale is $4X^m A^2 S_{m-2}$. The gain of $\sqrt m$ in~\eqref{eq:ascent} must hold even for $A$ exponential in a power of $n$. In descent we can afford polynomial losses in $l$, because each subsequent square root halves the logarithm of the loss.

\subsection{One improvement and its iteration}

\begin{proposition}\label{prop:gain}
For a polynomially bounded power of two $A_*(n)$ and every power of two $A\ge A_*(n)$ with $\log A\le\poly(n)$, a routine for $\prm(A)$ gives one for $\prm(A/2^{\lceil\log_2(2n)\rceil})$. It uses at most $\poly(n)$ calls to the old routine and $\cost(n,\beta)$ additional time and qubits, in the worst case. Each call passes the original input unchanged or has length polynomial in $n,\log A$.
\end{proposition}
\begin{proof}
Choose $D$ below and assume $A\ge D^2$. Apply the old routine once on $(V,g,X)$, retrying on failure, to obtain $\phi$ on $L_1$ with majorizer $2AXg$. Squaring gives the form on $L_2$, and we use the standard form on $L_0$. Starting at $m=4$, compute forms for the even degrees through $D$ by Lemma~\ref{lem:ops}, with
\[
          S_m=\left\lceil p^C A^2 S_{m-2}/\sqrt m\right\rceil_2 .
\]
Here $\lceil t\rceil_2$ is the smallest power of two at least $t$. The ratios of consecutive even scales $S_m/S_{m-2}$ are at least two, so the hypotheses hold. Since $\prod_{i=1}^{m/2}(2i)\ge(m/e)^{m/2}$, there is an absolute $C_1$ such that
\begin{equation}\label{eq:factorial}
                  S_m\le (p^{C_1} A m^{-1/4})^m .
\end{equation}

Take $Z$ a dyadic power between $2p^{C_1} A D^{-1/4}$ and twice this number. For $D/2< m\le D$ the even degrees have scale at most $(XZ)^m$. For $l=D/2,D/2-1,\ldots,1$ compute a new form by descent. Use the new forms at indices $j>l$ when available, and the ascending ones otherwise. We claim a bound
\[
                    (XZ)^l F(l),\qquad F(l)=(p(l+1))^{C_2}
\]
for the new scales. For even $j\le l$, including zero, the old scale is at most $(Xp^{C_1} A)^l\le (XZ)^{2l}$. For larger indices the scale is at most $(XZ)^{2l}F(2l)$ by induction. Choose $C_2$ large enough that $p^C(l+1)^C\sqrt{F(2l)}\le F(l)$. This proves the claim. In particular the integral form at $l=1$ dominates $g/3$ and is at most
\[
                   p^{C_3} A D^{-1/4}Xg
\]
for an absolute $C_3$. Choose $D$ the dyadic ceiling of $(2n)^{C_4}$ with $C_4$ sufficiently large that $p^{C_3}D^{-1/4}\le1/(4n)$ for every $n\ge2$. This is possible since $D$ enters $p$ only through its logarithm. Take $A_*=D^2$.

Under the promise the expected number of calls is $O(D)$, including retries. The bit bounds for the sequence of forms are given in Appendix~\ref{app:bits}. Impose separate cutoffs of eight times the bounds for the expected number of calls and for the expected additional work. By Markov's inequality and a union bound the probability of a timeout is at most $1/4$. Check~\eqref{eq:weak} before returning. This also handles executions outside the promise.\qed
\end{proof}

\begin{theorem}\label{thm:form}
For $2\le k\le n$, there is a routine for $\prm(A_0)$, $A_0=\poly(n)$ independent of $k$, of worst-case time
\begin{equation}\label{eq:trade}
 \exp\!\left(O\!\left(k+\frac nk\log(2k)+\log^2 n\right)\right)\poly(\beta)
\end{equation}
and simultaneous qubit count $\cost(n,\beta)$.
\end{theorem}
\begin{proof}
We describe the starting approximation. On the underlying Euclidean lattice of dimension $2N=n$, classical block reduction with block parameter $k$ produces a nonzero vector of length at most
\[
                C_k e^{-\dd V/2},\qquad
                \log C_k=O((n/k)\log(2k)),
\]
in $2^{O(k)}\poly(\beta)$ time. Here $c_E\le2$, as shown in Appendix~\ref{app:bits}, which also gives a proof of the block bound. Saturate the line $Y$ it spans. By the arithmetic-geometric mean inequality and the promise,
\[
          \dd V/2-\log C_k\le\dd Y\le x,\qquad
          \dd(V/Y)\le\dd V/2+\log C_k\le\log C_k.
\]
These are upper bounds for both lines in an integral splitting. By Lemma~\ref{lem:line} below, we can round a multiple of $g$ block by block in this splitting with operator error at most $\poly(n)C_k^2 X$. Taking a multiple twice the error bound plus one gives~\eqref{eq:weak} for a power of two $A$ with
\[
          \log A=O(h),\qquad h=\log(2n)+(n/k)\log(2k).
\]
A fixed cutoff on the line computations gives success at least $3/4$.

Repeat Proposition~\ref{prop:gain} until $A<A_*$. We may then use $A_0=A_*$. There are $O(1+h/\log n)$ levels with branching $n^{O(1)}$, hence $\exp(O(h))$ nodes. At every node the input is the original one or has length bounded by the same polynomial in $n$. In particular, we do not iterate a polynomial in $\beta$ down the tree. The cost at each leaf is at most $\exp(O(k+\log^2 n))\poly(\beta)$ and the additional cost at each internal node is $\cost(n,\beta)$. This gives~\eqref{eq:trade}.

The exponential block computation is classical. The recursive calls have classical inputs and outputs. After a call the quantum registers may be reset, so the maximum number of simultaneous qubits is bounded by the cost of the quantum part at one node. This counts classical storage separately.\qed
\end{proof}

%% file: construction.tex
\section{The rank-two construction}\label{sec:step}

We prove the two tensor operations in Lemma~\ref{lem:ops}, which give the approximation improvement used by the attack. We follow the improvement argument of Anthropic~\cite[Secs.~18--22]{Anthropic}. We use the input form on $L_m$ to round a functional $\chi$, and forms on lower powers to round a quadratic form $q$ vanishing on pure powers. Keeping these costs separate will allow us to choose the aspect ratio of the next plane independently of the cutoff used on that plane.

\subsection{Rounding a binary form}

Write $\tau=\tau_E$ and $\OO^\sharp=\{a\in E:\tau(a\OO)\subseteq\Z\}$. We use $M\OO^\sharp\subseteq\OO$ and put $b_0=NM^2$ (Appendix~\ref{app:bits}). If $L$ is a projective module, the pairing $f\mapsto\tau\circ f$ identifies $L^\vee=\Hom_{\OO}(L,\OO)$ with the integer dual of $\OO^\sharp L$. This follows on fractional ideals by trace duality and then on direct sums. If $\phi$ is a positive integral form on $L$, then $b_0\tau\phi$ is an integral positive form on $\OO^\sharp L$.

\begin{lemma}\label{lem:round}
Given a form of scale $s$ on $L_j$ possibly tensored by a line, $j\le2D$, one can round any $E$-linear functional to an integral one with error at most $p^{O(1)}\sqrt s$ at all unit powers and all places. The expected cost is $\cost(n,\beta)$.
\end{lemma}
\begin{proof}
Use~\eqref{eq:sampler} with $B_{\Z}=b_0\tau\phi$, $S=128b_0N\tau G$, the given center and error $1/8$. The relative trace is at most $1/128$. For the ideal sample the deviation on a real vector $w$ is at most $\sqrt{t S(w)}$ except with probability $3e^{-\pi t}$ for $t\ge1$ by Lemma~\ref{lem:mass}. For evaluation at one place apply this to vectors supported there, multiplying by $N$ to undo the normalized trace. Taking real and imaginary parts costs at most a constant factor. The finite sets of Lemma~\ref{lem:net} have polynomial size in $D$ and control the supremum within a factor two. A union bound with $t=O(\log(nD))$ gives the claim. Check the evaluations and repeat as necessary. The margin allows all tests to be made with bounded precision.\qed
\end{proof}

To apply this lemma to bilinear forms, represent $F$ on $L_m$ by $F(u\pow m,v\pow m)$, a polynomial of bidegree $(m,m)$. Put $[u,v]=u_1v_2-u_2v_1$. Here $u,v$ are column vectors in a basis of $V\otimes E$. Let $\Sform^a$ consist of symmetric forms divisible by $[u,v]^a$. For even $a$, division by this factor and evaluation at $u=v$ gives the component in the quotient $\Sform^a/\Sform^{a+2}$. Its domain as a functional is
\begin{equation}\label{eq:component}
                    C_a=L_{2(m-a)}\otimes(\det V)\pow a .
\end{equation}
For example, when $m=2$, a symmetric biform vanishing on the diagonal is a multiple of $[u,v]^2$. For larger $m$ we can divide by the same square, take the diagonal component again, and continue. This gives the binary Clebsch--Gordan filtration. Given a component $f$, its lift $\ell_a(f)$ is $[u,v]^a$ times the polarization of $f$ with $m-a$ arguments of each kind. The polarization is normalized to equal $f$ on the diagonal. Let $\norm{f}_{\flag}$ denote the supremum on unit powers, and $\norm{F}_{\op}$ the local operator norm for $T_m$. The following three facts are proved in Appendix~\ref{app:binary}. We say that a component $a$ vanishes on $(y,y)$ when $\ell_a(f)(y,y)=0$ for all $f$.
\begin{enumerate}
\item The lifts give a direct sum over even $a$. An integral component multiplied by two has an integral symmetric lift in $\Sform^a$, possibly different from $\ell_a$. If all higher components vanish on $(y,y)$ with $y\in L_m$, then $2\ell_a(f)(y,y)\in\OO$ for every integral $f$.
\item We have $\norm{\ell_a(f)}_{\op}\le B_a\norm{f}_{\flag}$, where $B_0=2$, all $B_a\le 2(m+1)$ and
\begin{equation}\label{eq:weights}
              B_a\le C(Ca/m)^{a/2}\qquad(1\le a\le m/2)
\end{equation}
for an absolute $C$. In particular $B_2=O(1/m)$ for $m\ge4$.
\item For the fixed even integer $h=16$, projection $\proj$ onto the components $a<h$ along $\Sform^h$ has operator norm bounded by an absolute constant times the supremum of the original bilinear form on pairs of unit powers.
\end{enumerate}

Here and below an empty terminal interval contributes zero. To round a target in $\Sform^a$, work in increasing even indices $i\ge a$. Round half the current component, double it and subtract an integral lift. Record the error using $\ell_i$, and remove it before proceeding to the next component. More precisely, for residual $F$ with first component $f$, choose an integral lift $J$ of $2f'$ and continue with $F-J-\ell_i(f-2f')$. The final integral sum differs from the target by the sum of the recorded errors, up to a residual in the first omitted space. Thus a form of scale $s_i$ on $C_i$ incurs operator error at most $p^{O(1)} B_i\sqrt{s_i}$. No bound on the integral lift itself is needed for this norm estimate.

\paragraph{Descent.}
Apply this rounding with $m=l$ and all even indices to a multiple of $T_l$. Since $\dd V\le0$, Lemma~\ref{lem:line} gives forms of scale $p^{O(1)}$ on $(\det V)\pow a$ directly, without raising a loss to the power $a$. Tensoring with the forms in the hypothesis gives scales at most $p^{O(1)}H$ on~\eqref{eq:component}. The total operator error is at most $p^{O(1)}(l+1)^2\sqrt H$. Choose a dyadic multiple between twice and four times an upper bound of this size, at least two. The integral form is then between half and twice this multiple of $T_l$. Taking twice the multiple times $(l+1)T_l$ as majorizer proves~\eqref{eq:root}.

\subsection{One exceptional direction}

We start the ascent with the product form of scale $s=4A^2 X^m S_{m-2}$ on $L_m$. At every even $a\ge2$ the square of the form on $L_{m-a}$, together with the determinant line, gives a form on $C_a$ of scale
\[
                  s_a\le p^{O(1)}(X^{m-a}S_{m-a})^2.
\]
Write $T=T_m$, $d_m=m+1$ and $L=X^m S_{m-2}/m$. The assumptions on $S_i$ give
\begin{equation}\label{eq:twosums}
 \sum_{a\ge2} B_a\sqrt{s_a}\le p^{O(1)}L,\qquad
 \sum_{a\ge h} B_a\sqrt{s_a}\le p^{O(1)}L/d_m .
\end{equation}
Indeed, for $a\le\sqrt m$ use~\eqref{eq:weights}. The term $a=2$ costs $O(1/m)$ after removing the common factor $p^{O(1)} X^m S_{m-2}$. The sum from $a=4$ is bounded by a geometric series starting at $(C/\sqrt m)^2$, and from $a=h$ it starts at $(C/\sqrt m)^8$, for $m$ large enough. For $a>\sqrt m$ use $2(m+1)$ and the ratio bound in Lemma~\ref{lem:ops}. The sum is $O(m^2 e^{-\sqrt m/(1000n)})=O(n^8/m^2)$ after increasing the constant, by boundedness of $t^8 e^{-t}$. Bounded $m$ is covered by changing absolute constants.

Choose $\lambda=p^{c_1}L$, $\delta=\lambda/(64d_m)$ and a power of two $I$ between $p^{c_2}\sqrt s$ and twice this number. We take $c_1$ sufficiently large to cover both errors in~\eqref{eq:twosums}, including the rounding factors, then $c_2$ sufficiently large relative to $c_1$. Put $k_0^2=I^2/\lambda$. We will construct an integral functional $\chi$, an integral symmetric form $q$ vanishing on powers, and a metric $G$ such that
\begin{align}
 K_0&=q+\chi^2/k_0^2\succeq\delta T,\qquad
 \tr(G_v^{-1}K_{0,v})\le1,\qquad G_v(z,\bar z)\le p^{O(1)}\lambda ,
 \label{eq:exception}\\
 &|\chi_v(z)|\le5I/4,\qquad
 |\chi_v(z)|\ge3I/4\quad\text{if }z\text{ is a real unit power}.
 \label{eq:chi}
\end{align}
The last bound on $G$ and the upper bound on $\chi$ hold on all unit powers. The exponent in the bound on $G$ is independent of $c_2$. A further property, needed for sampling, is that no line of $L_m$ has positive degree in $K_0$ under the original promise.

\paragraph{Rounding the direction.}
Put $j=m/2$. On $L_m\subset L_j\otimes L_j$ let $\psi_0$ be contraction by $T_j$. Round $I\psi_0$ by Lemma~\ref{lem:round} and put $\psi=\chi/I$. The lift of $\psi-\psi_0$ as the zeroth component of a form on $L_j$ has operator norm at most $1/4$ since $B_0=2$. Thus $T'_j=T_j+\ell_0(\psi-\psi_0)$ is between $3T_j/4$ and $5T_j/4$. On powers $\psi(u\pow m)=T'_j(u\pow j,u\pow j)$, which proves~\eqref{eq:chi}. Restrict $(T'_j)^{\otimes 2}$ to $L_m$ to obtain $Q$ between $9T/16$ and $25T/16$. Now $Q-\psi^2$ vanishes on powers, so it belongs to $\Sform^2$.

\paragraph{Rounding the quadratic form.}
Put $\Psi=\lambda\psi^2$. Round $\lambda Q-\Psi$ through the components $2\le a<h$. By~\eqref{eq:twosums} we obtain an integral $F\in\Sform^2$ and a metric $K_1$ such that
\[
     F+\Psi-K_1\in\Sform^h,\qquad
     \lambda T/2\preceq K_1\preceq2\lambda T .
\]
Indeed, take $K_1$ equal to $\lambda Q$ plus the signed sum of the errors, of operator norm at most $\lambda/16$.

Using a multiple of $T$ to majorize $K_1$ would cost a factor $d_m$ in~\eqref{eq:exception}. The second inequality of~\eqref{eq:twosums} leaves enough precision to change the high components while preserving positivity. By Lemma~\ref{lem:compress} there is a positive semidefinite $J$ of rank $p^{O(1)}$ with $J_v(z,\bar z)\le p^{O(1)}\lambda$ on unit powers, and a metric $K_2$ such that
\[
 K_2-K_1\in\Sform^h,\qquad J+4\delta T\preceq K_2\preceq J+6\delta T .
\]
Round $K_2-\Psi-F$ in $\Sform^h$ with error at most $\delta$ and add the integral result to $F$ to get $q$. Then $J+3\delta T\preceq K_0\preceq J+7\delta T$. We can use
\[
                  G=2\max(1,\rk J)J+14d_m\delta T .
\]
Each of the two summands of the upper bound on $K_0$ contributes at most $1/2$ to the relative trace. This proves~\eqref{eq:exception}.

\paragraph{Lines of positive degree.}
Suppose $\mathfrak a y\subset L_m$ has positive degree in $K_0$. Assume some even component $a\ge2$ is nonzero on $(y,y)$, and take the largest such $a$. Let $z_a\in C_a\otimes E$ represent $f\mapsto\ell_a(f)(y,y)$. By integral lifting, $2\mathfrak a^2 z_a\subseteq C_a$. Denote the form on $C_a$ by $\phi_a$. Taking $f=\phi_a(\cdot,z_a)$ locally and using Cauchy--Schwarz yields
\[
     \phi_a(z_a)^{1/2}\le B_a\sqrt{s_a}\,T(y).
\]
For $a\ge h$ the right side is at most $\delta T(y)/2$. For $a<h$ we have $K_0(y)=K_1(y)\ge\lambda T(y)/2$ since all higher components vanish, and the right side is at most $\lambda T(y)/4$. Both follow by taking $c_1$ large in~\eqref{eq:twosums}. Hence $4\phi_a(z_a)$ is nonzero in $\mathfrak a^{-4}$ with each local value at most $K_0(y)^2$. This contradicts $\Nm(\mathfrak a)^2\prod_v K_{0,v}(y)<1$.

It follows that $y$ is proportional to a pure power by Lemma~\ref{lem:binary}. Its saturation is $Y\pow m$ for a saturated line $Y$ of $V$, by taking a projective complement of $Y$. On this line $q$ vanishes and $K_0\succeq(9\lambda/16)T$. The degree is therefore at most $mx-\frac12\log(9\lambda/16)<0$, since $S_{m-2}\ge m$. This proves the assertion.

\subsection{Completing the form by a plane query}

The two costs now enter through $\lambda$ and $I^2$. In the parameters of~\cite[Defs.~22.2 and 22.5]{Anthropic} one parameter controls the tensor improvement, the shear and the cutoff. Here the shear will depend on $A$ while the cutoff depends only on $p$. For a positive number $w$ and a shear $t$ use the plane metric
\[
                g_{w,t}(a,b)=w(a-tb)^2+b^2/w .
\]
We seek an integral functional $\xi$ for which $\xi-t\chi$ is small on unit powers. Pulling the plane metric back by $(\xi,\chi)$ then costs roughly $w\lambda+I^2/w$. Choose
\[
                 w=\lceil A\sqrt m\rceil_2,\qquad X'=p^{c_3}
\]
with a large absolute $c_3$. Since $I^2/\lambda\ge 4p^{2c_2-c_1} A^2 m$, we can require $k_0^2\ge p^{c_4}w^2$ for any fixed $c_4$. After fixing $c_1$ in~\eqref{eq:twosums} and $c_3$ in Lemma~\ref{lem:smooth} below, choose $c_4$ to meet the next variance bound, then $c_2$ to meet both this requirement and the rounding bound for $\chi$.

\paragraph{The sample.}
Let $\Phi'=128 b_0 N G$. Let $u$ satisfy $\chi(u)=1$ and be $\Phi'$-orthogonal to $\ker\chi$. At each place define
\[
   \Phi_s=\Phi'+(s^2-\Phi'(u))\chi^2,\qquad
   s_1^2=256 b_0 N,\qquad s_0=1/((2n)^5w).
\]
Testing the minimum $\Phi'_v(u)$ on a real unit power divided by its $\chi_v$-value gives $\Phi'_v(u)\le p^{O(1)}/k_0^2\le s_0^2$. Thus $\Phi_{s_1}\succeq\Phi_{s_0}\succeq\Phi'$. Sample $\xi\in L_m^\vee$ centered at zero using $S=\tau\Phi_{s_1}$ and $B_{\Z}=b_0\tau(q+\chi^2)$ on $\OO^\sharp L_m$. This is integral positive since $k_0\ge1$. The relative trace is at most $1/128+1/256$ by $q\preceq K_0$ and $\Phi_{s_1}^{-1}(\chi)=1/s_1^2$ at each place. Thus~\eqref{eq:sampler} applies with statistical error $1/8$.

Set $t=\xi(u)$. For an exact draw, except with probability $1/16$,
\begin{equation}\label{eq:transverse}
                    \norm{\xi-t\chi}_{\flag}\le p^{O(1)}\sqrt\lambda .
\end{equation}
Indeed, evaluate on $z-\chi(z)u$, whose $\Phi_{s_1}$-norm squared is at most $\Phi'(z,\bar z)$, and use the tail and finite tests of Lemma~\ref{lem:round}. We test this bound with the same constant slack. Reduce $t$ modulo $\OO$ by subtracting $a\in\OO$, replacing $\xi$ by $\xi-a\chi$ at the same time. Round the reduced $t$ to $\tilde t$ with error at most $1/(16w)$ at every place by rounding its coefficients. The squared metrics are within factors $2/3$ and $3/2$ by the triangle inequality.

\begin{lemma}\label{lem:smooth}
Under the original promise, for the exact draw, the plane $(\OO^2,g_{w,\tilde t})$ has every line of degree at most $x'=\frac12\log X'$ except with probability $1/16$.
\end{lemma}
\begin{proof}
We give the smoothing argument because $w$ can be exponentially large compared with $X'$. Before reduction, add to $t$ an independent continuous Gaussian $\omega$ of density proportional to $\rho_{s_0}(\omega)=\exp(-\pi\tau(\omega^2)/s_0^2)$ on $E_\R=E\otimes_\Q\R$. We claim that $t+\omega\bmod\OO$ has density at most three relative to uniform probability.

On $\OO^\sharp L_m$ the minimum nonzero squared value of $b_0\tau K_0$ is at least one. Indeed $My\in L_m$ and the line through it has nonpositive degree, so $\tau K_0(My)\ge1$. The relative trace against $\tau\Phi_{s_0}$ is at most $1/128$. The Gaussian mass of this lattice for $\tau\Phi_{s_0}$ is therefore at most $3/2$ by Lemma~\ref{lem:mass}. Here integrality of $K_0$ is unnecessary.

Write $D_s(f)=\exp(-\pi(\tau\Phi_s)^{-1}(\tau\circ f))$. At $z\in E_\R$ the unnormalized density is
\[
 \sum_{\xi\in L_m^\vee,\ a\in\OO}D_{s_1}(\xi)\rho_{s_0}(\xi(u)-a-z)
 =\sum_{f\in L_m^\vee}D_{s_0}(f-z\chi)\sum_{a\in\OO}\rho_{s_1}(f(u)+a).
\]
Substitute $f=\xi-a\chi$ and split off the direction $u$ to get the identity. By Poisson summation the inner sum is at most $2s_1^N/\covol(\OO)$. Indeed $\OO^\sharp$ has minimum at least $1/M$, and $s_1/M=16N$ makes the nonconstant dual mass less than one by packing in shells. Again by Poisson summation, the sum of $D_{s_0}(f-z\chi)$ divided by $\sum_\xi D_{s_1}(\xi)$ is at most $(3/2)(s_0/s_1)^N$, using the mass estimate and the change of determinant in the $N$ directions of $u$. The remaining normalization is $\covol(\OO)/s_0^N$. This proves the density bound.

For a uniform shear modulo $\OO$, a line of degree above $x'-\log 2$ contains by Minkowski's theorem a nonzero pair $(a,b)$ of averaged length at most $4\sqrt N e^{-x'}$ since $c_E\le2$. Here $b\ne0$, as the horizontal line has degree $-\frac12\log w$. Put $R_1=4\sqrt{Nw}e^{-x'}$. If $R_1<1$ there is no such $b$. Otherwise there are at most $(1+2R_1)^N$ choices by the minimum of $\OO$. For fixed $b$, multiplication by $b$ preserves Haar probability on the torus. Thus the chance of distance at most $R_1/w$ from $\OO$ is at most $(C R_1/w)^N$ by ball volume and $c_E\ge N^{-1/2}$. The union bound gives $(C' N/X')^N$.

With probability at least $99/100$, $\max_v|\omega_v|\le 1/(16w)$ by the ordinary Gaussian tail bound, since each component has variance $Ns_0^2/(2\pi)$. On this event the norms for the rounded and smoothed shears, up to integral translation, are within a factor two. A violation at the rounded shear implies the preceding event for the smoothed one. The density bound and a sufficiently large $c_3$ prove the lemma.\qed
\end{proof}

\paragraph{Cost of the pullback.}
Invoke $\prm(A)$ at $g_{w,\tilde t},X'$ and accept only a checked form $h$. The plane is free of determinant one. Accounting for~\eqref{eq:transverse}, Lemma~\ref{lem:smooth}, sampling error and the failure probability of the old routine gives success at least $1/2$ per trial. No continuous noise is added by the algorithm. With $f=(\xi,\chi)$ after the translation and $a'=3AX'/2$, we have
\[
 \chi^2/k_0^2\preceq (2/9)g_{w,t}\circ f\preceq h\circ f
 \preceq a' g_{w,t}\circ f.
\]
Here $k_0^2\ge9w/2$. Thus $q+h\circ f$ is integral positive and is bounded above by $K_0+a'w(\xi-t\chi)^2+(a'/w)\chi^2$. A majorizer is three times the same expression with $G$ replacing $K_0$, since each added form has rank at most one locally. Its scale is bounded by
\[
 p^{O(1)}\bigl(\lambda+A(w\lambda+I^2/w)\bigr)
 \le p^{O(1)} A^2 X^m S_{m-2}/\sqrt m .
\]
The last inequality uses $w\asymp A\sqrt m$, $\lambda=p^{c_1}X^m S_{m-2}/m$ and $I^2\asymp p^{2c_2}s$. This is~\eqref{eq:ascent}. The rounded shear has $O(\log(2Nw))$ bits per coefficient. Appendix~\ref{app:bits} gives the remaining bit bounds. This completes the proof of Lemma~\ref{lem:ops}.

%% file: reconstruction.tex
\section{Completing the attack}\label{sec:complete}

The rank-two routine now has polynomial approximation factor, but it still assumes that no line exceeds the cutoff. We first remove this promise to obtain the complete plane oracle. We then use the one-field reduction to compute the exact filtration required by the recovery algorithm of Section~\ref{sec:attack}.

\subsection{Recovering a line from promised forms}\label{sec:recover}

Failure of $\prm(A_0)$ does not exhibit a line above the cutoff. Even a successful call can leave an additive uncertainty of order $\log n$ in the maximum line degree. We reduce the uncertainty to $O(1/n)$ by continuing the ascent of Section~\ref{sec:gain} with a slowly growing sequence of scales. We then determine the direction of a dense line by testing its reductions.

\begin{lemma}\label{lem:value}
For a plane $V$ of nonpositive degree, let $u(V)$ be the maximum of zero and the degrees of its lines. With the bounds of Theorem~\ref{thm:form} we can return, with probability at least $3/4$, a positive rational $U$ such that
\begin{equation}\label{eq:value}
              u(V)\le\tfrac12\log U\le u(V)+1/(32n).
\end{equation}
A returned value always satisfies the first inequality.
\end{lemma}
\begin{proof}
For a trial $X\ge1$ run the ascending construction of Proposition~\ref{prop:gain} with $A=A_0$. We now choose a new degree $D$. Take an even $m_0\ge4$ with $\sqrt{m_0}\ge p^C A_0^2$ and let $H$ be a power of two at least $\max(4A_0^2,p^C A_0^2,4)$ and less than twice this maximum. Use
\[
 S_0=1,\quad S_2=4A_0^2,\qquad
 S_m/S_{m-2}=
 \begin{cases}
 H & 4\le m\le m_0,\\
 1+1/(200n) & m_0<m\le D.
 \end{cases}
\]
Both ratios dominate the required multiplier $p^C A_0^2/\sqrt m$ in their respective ranges. The ratio condition of Lemma~\ref{lem:ops} follows from $\log(1+1/(200n))\ge1/(400n)$. Choose $m_0,D$ so that $S_{m_0}\ge D$ and
\[
          \frac{\log(2S_D)}{2D}\le\frac1{128n}.
\]
For example, take $m_0$ the dyadic ceiling of $(2n)^c$ and $D=m_0^3$. For sufficiently large absolute $c$, the initial segment contributes $O(m_0\log H/D)$ to the left side, and the remaining segment contributes at most $1/(800n)$. These choices satisfy $S_{m-2}\ge m$ at every step.

On completion check positivity and integrality of $\phi$ on $L_D$, and check $\phi_v(z,\bar z)\le 2X^D S_D$ on all unit powers by the finite tests of Appendix~\ref{app:binary}, allowing slack from $X^D S_D$. On any acceptance~\eqref{eq:weakduality} gives $u(V)\le\frac12\log X+\log(2S_D)/(2D)$. When $\frac12\log X\ge u(V)$ the run succeeds with probability at least $3/4$ using cutoffs as in Proposition~\ref{prop:gain}.

Try $X=(1+1/(64n))^j$ starting at $j=0$ up to a polynomial bound covering $u(V)$, available from the input Gram matrix (Appendix~\ref{app:bits}). Use the first accepted $X$ and take $U=X(1+1/(32n))$. The added half-logarithm lies between $1/(128n)$ and $1/(64n)$. If the first grid point above or at $u(V)$ accepts, or an earlier point did, then~\eqref{eq:value} holds. Report failure if none accepts. The polynomial number of trials preserves~\eqref{eq:trade}.\qed
\end{proof}

\begin{proposition}\label{prop:full}
We can implement $\ranktwo(4A_0)$ in the time and qubit bounds of Theorem~\ref{thm:form}, with success probability at least $3/4$ and otherwise explicit failure.
\end{proposition}
\begin{proof}
On the requested free plane $V$ first try $\prm(A_0)$ with $X=4e^{2\kappa}$, amplifying to failure at most $1/8$ under its promise. Every returned form suffices. It remains to ensure success if $u=u(V)>\kappa+\log2$. In that case there is a unique saturated line $Y$ of degree $u$, and every line with a different span has degree at most $-u$. Indeed the degrees of two distinct saturated lines sum to at most $\dd V=0$ by the inequality in Lemma~\ref{lem:polygon}.

Choose a prime $\ell\equiv1\bmod M$ of size polynomial in $n$ by Linnik's theorem~\cite[Thm.~1.1]{Xylouris}. Trial search suffices. The prime splits completely in $E$. To find the primes above it, enumerate elements of order $M$ in $\mathbb F_\ell^\times$, evaluate $\zeta_M$ at each, and take the distinct kernels on $\OO$. Fix $\pp\mid\ell$ and a positive integer $e$. A free direct summand $T$ of rank one modulo $\pp^e$ gives a sublattice $V_T$, its preimage in $V$. This plane has degree $-e\log(\ell)/N$. Write $T_Y$ for the reduction of $Y$, a direct summand by projectivity. Then
\begin{equation}\label{eq:digit}
 u(V_{T_Y})=u,\qquad
 u(V_T)\le\max(0,u-\log(\ell)/N)\quad(T\ne T_Y).
\end{equation}
For the second inequality, a line with saturation $Y$ in $V$ loses index at least $\ell$ in $Y$, since two distinct summands of the same size cannot contain one another. Lines with a different span have degree at most $-u$ even after saturation. In particular the gap in~\eqref{eq:digit} is at least $\min(u,\log(\ell)/N)>1/(32n)$. Increasing $e$ does not reduce this lower bound.

At $e=1$ evaluate Lemma~\ref{lem:value} on the $\ell+1$ possibilities and keep a maximizer. At each further digit evaluate only the $\ell$ lifts of the selected summand and again keep a maximizer. Indeed $\OO/\pp^e\simeq\Z/\ell^e\Z$ by the valuation of rational integers and cardinality. Normalize one unit coordinate to one, so only one new digit is free. Whenever all estimates satisfy~\eqref{eq:value} this gives the correct reductions at every digit.

In a fixed integer basis of $V$, bound the absolute values of the maximal minors of a primitive basis for $Y$ by $H_0=2^{\poly(\beta)}$ as in Appendix~\ref{app:bits}. Take the first $e$ with $\ell^e>2H_0^2$. Combining the reductions at all primes above $\ell$ gives the rank-$N$ direct summand $Y\bmod\ell^e V$. Choose pivot rows independent modulo $\ell$ and normalize them to the identity. Each entry is now a ratio of two maximal minors with denominator prime to $\ell$. It is determined uniquely by its residue since the modulus exceeds $2H_0^2$. For a residue $z\bmod m$ of $a/b$ in lowest terms with $b>0$, the equation $zb-a=jm$ gives $|z/m-j/b|<1/(2b^2)$, so continued fractions recover the ratio. Saturate the reconstructed rational column space in $V$.

On all runs verify the module structure, rank, saturation and strict degree test before returning a line. If a required computation fails, report failure. There are polynomially many calls even along an erroneous sequence of choices. Taking the minimum of independently returned upper bounds amplifies Lemma~\ref{lem:value}. If there are at most $J$ estimates, amplify each conditionally on the history to error at most $1/(8J)$. The probability of any inaccurate estimate or missing value is then at most $1/8$. The number of estimates before amplification is at most $N(\ell+1+(e-1)\ell)$, since we work at each split prime separately. Enumerating the summands at the final precision directly would require $\ell^{e-1}(\ell+1)$ choices even at one prime. The preimages have integer index at most $\ell^e$ and admit bases of polynomial bit length by Hermite reduction. The planes have nonpositive degree throughout. This proves the proposition.\qed
\end{proof}

%% file: filtration.tex
\subsection{Computing the filtration for recovery}\label{sec:final}

The complete plane oracle now has polynomial quality. We use it to prove Theorem~\ref{thm:filtration}, which supplies the rank-three computation in the recovery algorithm of Section~\ref{sec:attack}. The polynomial approximation factor keeps the sampling dimension polynomial in the one-field algorithm.

\begin{proposition}[One-field approximation, special case of {\cite[Prop.~1]{Kim}}]\label{prop:kim}
Let $U$ be a projective lattice over $\OO$ of fixed rank with positive metric over $E$. Given a correct $\ranktwo(A)$ oracle for $A=\poly(n)$, the integral sampler~\eqref{eq:sampler} and accuracy $0<\eta\le1$ with $1/\eta=\poly(n)$, one can obtain a subchain of the canonical filtration, including the endpoints, whose polygon $P$ satisfies
\[
                         P\le P_U\le P+3\eta/16.
\]
Every completed call gives this guarantee. Counting oracle calls as single steps, the expected number of steps is polynomial in $n$ and the written input length. The sampler ranks and the complete plane request lengths are polynomial in $n$. Sampling inputs have polynomial bit length.
\end{proposition}

For clarity, the field parameter in~\cite[Prop.~1]{Kim} is $M$, the ground degree there is $N$, and the module rank there is the rank over $E$. With fixed rank, the degree bound in~\cite[Eq.~(19)]{Kim} has logarithm $O(\log(2M)+\log A+\log(1/\eta))$. Equations (20), (21) and (38) there give the costs just stated. The metric in each query is $w(a-tb)^2+w^{-1}b^2$ after rounding, and the requested inequalities are exactly~\eqref{eq:plane}. We use the proposition prior to the induction on subfields in~\cite[Sec.~5]{Kim}. The supplied answers are checked and have polynomial bit length by Appendix~\ref{app:bits}.

\begin{proof}[of Theorem~\ref{thm:filtration}]
First work over $E$. We recall the gap amplification of Anthropic~\cite[Sec.~24]{Anthropic} with the split prime used by Kim~\cite[Lem.~14]{Kim}. Choose $\pp\mid\ell$ as in Proposition~\ref{prop:full}. For every nonzero proper subspace of $U/\pp U$ apply Proposition~\ref{prop:kim} to its preimage with $\eta=1/(4N)$. There are polynomially many such subspaces since the rank is fixed. Include the endpoints and saturate the resulting candidates in $U$.

To see why every proper canonical term $W$ occurs, use the preimage $W+\pp U$. Intersecting the original chain with this lattice keeps the quotients through $W$ and replaces each later quotient $Z$ by $\pp Z$. This can be checked after choosing an algebraic splitting of the chain. The real spans of the terms do not change, so the projection metrics are unchanged. Multiplication by the invertible ideal $\pp$ identifies saturated submodules and decreases every slope by $\log(\ell)/N$. Thus the new chain is canonical and the slope gap at $W$ exceeds $\log(\ell)/N$. A chord skipping this vertex loses height at least half the gap there. Indeed, if the horizontal distances to its endpoints are $a,b\ge1$, the loss is at least the gap times $ab/(a+b)$. The error $3/(64N)$ forces $W$ to occur. The upper hull of the candidates in the original metric therefore gives precisely the required chain, by Lemma~\ref{lem:polygon}. This argument places no lower bound on any original gap.

For a lattice over $K$ restrict scalars to $E$ with metric $\frac12\Tr_{K/E}h$. The integer lattice and Euclidean metric are unchanged. Multiplication by $\zeta_M$ acts isometrically, hence preserves each term by uniqueness. All terms are therefore $R$-modules. For an $R$-submodule of rank $j$ the restricted degree is
\[
                       2\dd_K W+2j\log(c_E/c_K).
\]
This also holds for the quotients. Semistability and strict slope order for the restricted chain imply the corresponding statements over $K$. The rank in the real algorithm is $2r$.

For $F\subseteq K$ extend the given lattice to $R\otimes_{\OO_F}U$ with its original Hermitian matrix. Extension preserves ranks and degrees by~\eqref{eq:degree}. Each canonical term of the extension is stable under $\mathrm{Gal}(K/F)$ by uniqueness, since the action permutes the local metrics. Its span descends to $F$, for instance by uniqueness of a reduced echelon basis. Intersect this descended span with $U$. Extending the resulting saturated submodule gives the original term, by extending a projective splitting. Thus the vertices descend and every original submodule extends with unchanged degree. The descended chain is canonical. This is the scalar extension argument of~\cite[Lem.~15]{Kim} applied directly with ambient field $K$.

For the cost analysis, retry checked plane calls until success. Each invocation has conditional expected multiplicity at most $4/3$. The one-field algorithm now has correct oracle replies. The polynomial expected number of calls and the bounded request sizes permit summation of their conditional expected costs. Use Theorem~\ref{thm:form} and Proposition~\ref{prop:full} with
\[
                      k=\min(n,\Ceil{\sqrt{n\log(2n)}}).
\]
Including the polynomial number of modifications, the resulting expected time is $\exp(O(\sqrt{n\log n}))\poly(B)$. A cutoff at three times an upper bound gives the required worst-case time and success probability. Every completed computation is correct irrespective of the sampling history. Only one quantum subroutine is active at a time. The rank and length bounds for the sampler and Theorem~\ref{thm:form} therefore give the claimed qubit bound.\qed
\end{proof}

For the RLWE input, apply this construction to the rank-three lattice $X$ of Section~\ref{sec:attack}. Restriction to $K^+$ uses rank at most six, so all rank-dependent constants are absolute. On the separation event its first nonzero term is $\OO_F(e_1,1,e_2)$. The final integer-linear-algebra readout therefore recovers the secret within the time and qubit bounds of Theorem~\ref{thm:main}.

%% file: binary.tex
\section{Estimates for binary forms}\label{app:binary}

We give elementary proofs of the binary tensor estimates used in Section~\ref{sec:step}. They play the roles of the filtration, projection and low-rank estimates of~\cite[Secs.~21 and 22.6]{Anthropic}. Only two variables are needed here.

We first record the elementary Gaussian estimates used in the rounding argument. They suffice at the widths used here. More general estimates appear in~\cite[Lem.~19.1]{Anthropic}.

\begin{lemma}\label{lem:mass}
On an integer lattice $\Lambda$ let $b,S$ be positive forms with $b(y)\ge1$ for $0\ne y\in\Lambda$ and $\tr(S^{-1}b)\le1/64$. Then
\[
                 \sum_{0\ne y\in\Lambda} e^{-\pi S(y)}\le1/50 .
\]
For a draw $f$ of the exact distribution in~\eqref{eq:sampler} on the integer dual, $|(f-c)(w)|\le\sqrt{tS(w)}$ except with probability at most $3e^{-\pi t}$.
\end{lemma}
\begin{proof}
The continuous Gaussian proportional to $e^{-\pi S(x)}$ has mean squared $b$-length $\tr(S^{-1}b)/(2\pi)$. Its mass in the open $b$-ball of radius $1/2$ is at least $1-1/(32\pi)$ by Markov's inequality. The translates of this ball by $\Lambda$ are disjoint, and the translate by $y$ has at least $e^{-\pi S(y)}$ times the original mass, by averaging the integrands at $x$ and $-x$. This proves the first bound. By Poisson summation, Gaussian normalizers on the dual with any two centers have ratio at most $51/49$. Completing the square gives
\[
 \mathbb E\exp(u(f-c)(w))\le(51/49)\exp(u^2 S(w)/(4\pi)).
\]
Optimizing the exponential Markov bound for each sign proves the second assertion.\qed
\end{proof}

\begin{lemma}\label{lem:net}
At each place a set of $\poly(m+1)$ unit powers suffices to estimate the supremum of the absolute value of a linear functional on unit powers to a factor $2$. The same holds for a bilinear form on pairs of unit powers and for its value on $(z,\bar z)$. The sets can be used with any fixed factor greater than one.
\end{lemma}
\begin{proof}
Use local orthonormal coordinates on the plane. On a great circle of the real unit sphere in $\C^2$, each function in question is a trigonometric polynomial of degree at most $2m$ in one argument, with other arguments fixed. Each Fourier coefficient is bounded by the global supremum. Summing the differentiated series bounds the derivative by $O((m+1)^2)$ times that supremum. A grid in the four real coordinates, projected to the sphere from the annulus of radii $1/2$ and $2$, gives a net of arc mesh $c/(m+1)^2$ with polynomial cardinality. Move one argument at a time. Taking $c$ sufficiently small gives any stated constant slack. The case of a line factor uses a unit generator. These points use only arithmetic and positive square roots at each real place.\qed
\end{proof}

\begin{lemma}\label{lem:binary}
The three component assertions of Section~\ref{sec:step} hold. If every component of positive even index vanishes on $(y,y)$ for $0\ne y\in L_m\otimes E$, then $y$ is proportional to a power over $E$.
\end{lemma}
\begin{proof}
In the orbit-sum basis the coefficients of the bihomogeneous polynomial of $F$ are precisely its matrix entries. A polynomial of bidegree $(b,b)$ vanishing on the diagonal vanishes on every proportional pair by homogeneity, so is divisible by the irreducible bracket. A symmetric polynomial with this property is divisible twice, since the quotient is skew. Division works integrally over a discrete valuation ring by primitivity. The diagonal map after division by $[u,v]^a$ gives the stated component, with the determinant factor accounting for change of coordinates. Its polarization is a section over $E$. Subtracting this section successively proves the direct sum.

For the integral assertion, a diagonal monomial of degree $2b$ can be split into two monomials of degree $b$. Add the transpose of the resulting biform and multiply by the even bracket power. This lifts twice the desired monomial. The same construction works in a pseudo-basis. For a fixed total multiplicity the product of the two coefficient ideals is independent of the split, including the contribution of the bracket. Equivalently, the cokernel of the integral component map is killed by two at every localization. Thus if all higher components vanish on $(y,y)$, for $f\in C_a^\vee$ the value $2\ell_a(f)(y,y)$ equals the evaluation of an integral lift there. Finally write $y_i$ for the orbit-sum coordinates of $y$, $0\le i\le m$. The quadrics $y_i y_{j+1}-y_{i+1}y_j$ for $0\le i<j<m$ vanish on powers and hence are in $\Sform^2$. If they all vanish, the two rows $(y_0,\ldots,y_{m-1})$ and $(y_1,\ldots,y_m)$ are proportional or one is zero. The resulting geometric progression or a single endpoint gives the claimed power.

\paragraph{Operator norms.}
Work in $\C^2$ with Hermitian unit sphere measure $\sigma$ of total mass one and put $u^m=u\pow m$ in this proof. In the symmetric tensor space we have
\begin{equation}\label{eq:resolution}
          (m+1)\int u^m(u^m)^*\,d\sigma(u)=\id .
\end{equation}
The diagonal terms in the orthonormal orbit basis are $(m+1)\binom mi\int_0^1 t^i(1-t)^{m-i}dt=1$ since $|u_1|^2$ is uniform on $[0,1]$. The off-diagonal terms vanish by phase integration. In particular for $b=m-a$, polarization gives
\[
 \ell_a(f)(u^m,v^m)=[u,v]^a(2b+1)
 \int f(z^{2b}) (z^*u)^b(z^*v)^b\,d\sigma(z)
\]
in unit determinant coordinates. The identity follows on the diagonal for the polarized part by~\eqref{eq:resolution}. At $a=0$, Cauchy--Schwarz applied to the integral for arbitrary tensor arguments gives the operator bound $(2m+1)/(m+1)\le2$. For general $a$, the same inequality on powers bounds the kernel by $2\norm f_{\flag}$. Using~\eqref{eq:resolution} on both sides gives $B_a\le2(m+1)$.

For the sharper estimate put $t=|[u,v]|^2=1-|u^*v|^2$. The largest eigenvalue of $uu^*+vv^*$ is $1+|u^*v|$, so $|(z^*u)(z^*v)|\le1-t/4$. Use half of the exponent $b$ for this bound and integrate the rest by Cauchy--Schwarz. Since $\int|z^*u|^b d\sigma(z)=1/(1+b/2)$, the kernel is bounded by
\[
                    4\norm f_{\flag}\,t^{a/2} e^{-bt/8}.
\]
By~\eqref{eq:resolution}, evaluation on powers times $\sqrt{m+1}$ is an isometry into $L^2(\sigma)$. Thus the operator norm is at most $m+1$ times the larger absolute row or column integral of the kernel, by the integral Schur test. For either variable fixed, $t$ is uniform. For $1\le a\le m/2$ the resulting factor is at most
\[
       4(m+1)\int_0^1 t^{a/2}e^{-mt/16}dt
             \le C(Ca/m)^{a/2}.
\]
The last inequality follows by maximizing $t^{a/2} e^{-mt/32}$ and integrating the remaining exponential.

\paragraph{Projection.}
Suppose a residual in $\Sform^a$ has absolute values at most $L$ on pairs of unit powers. For orthogonal unit vectors $u,z$, substitute $(u,u+t z)$ in its polynomial. The coefficient of $t^a$ is the diagonal component at $u$ times $[u,z]^a$. Its absolute value is at most $e^{1/2}m^{a/2}L$ by Cauchy's estimate on $|t|=1/\sqrt m$. For fixed $a<h$, the operator bound just proved cancels $m^{a/2}$, including $a=0$ and with a larger constant for $m<2h$. Subtracting the component increases the residual supremum by at most a constant factor. There are at most eight subtractions, proving the projection bound.\qed
\end{proof}

\begin{lemma}\label{lem:compress}
For $\lambda T/2\preceq K_1\preceq2\lambda T$ and $\delta=\lambda/(64d_m)$, we can compute $J,K_2$ as in Section~\ref{sec:step} in expected polynomial time in the written input and $D$.
\end{lemma}
\begin{proof}
We first approximate a form $B$ between $\lambda T/4$ and $3\lambda T$ by a sum of few squares modulo $\Sform^h$. At each place factor $B_v=\sum_i f_i^2$ into $d_m$ real squares. Take an average $A$ of $s$ independent squares $(\sum_i\varepsilon_i f_i)^2$ with uniform independent signs. For a fixed real vector $w$, the signed sum has second moment $B_v(w)$ and moment generating function bounded by $\exp(t^2B_v(w)/2)$, by $\cosh x\le e^{x^2/2}$. Hence the squared sum divided by $B_v(w)$, when nonzero in the denominator, has tail at most $2e^{-u/2}$ at $u$. Its centered moments in absolute value of order $j\ge2$ are at most $j! C^j$ by integration. Expanding the exponential shows that its centered moment generating function is at most $e^{C't^2}$ for small enough $|t|$. The exponential Markov bound gives failure probability $2e^{-\Omega_\epsilon(s)}$ for any fixed relative tolerance $\epsilon>0$ for the average.

Apply this estimate to sums and differences of real and imaginary parts of the vectors in Lemma~\ref{lem:net}. Polarization gives absolute error $O(\epsilon\lambda)$ on all tested pairs. Hence $s=O(\log(nD))$ suffices for probability at least $3/4$ over all places. With sufficiently small $\epsilon$, the projection bound gives
\[
              \norm{\proj(B-A)}_{\op}\le\lambda/32,\qquad
              A_v(z,\bar z)\le4\lambda
\]
on unit powers. To obtain one form over $E$, approximate the lists of signed functionals at all places by $E$-valued functionals before squaring. The signed functionals have local dual norm at most $\sqrt{3d_m\lambda}$. Approximating each signed functional to dual norm error $c\sqrt{\lambda/d_m}$ changes its square on any pair of unit vectors by at most $(2\sqrt3 c+c^2)\lambda$. Take $c$ small enough for slack in the two tests. Appendix~\ref{app:bits} explains the precision and size control. Test these conditions and retry on failure.

Put $B_0=K_1-5\delta T$. Starting there, construct such $A_i$ for $B_i$, and put
\[
              B_{i+1}=B_0+2\proj(B_i-A_i).
\]
The error bound keeps all $B_i$ in the required interval. Modulo $\Sform^h$ we have $B_i\equiv A_i+(B_{i+1}-B_0)/2$. Thus for $b$ the first integer with $2^{-b}4\lambda\le\delta$,
\[
               B_0\equiv J+2^{-b-1}(B_0+B_b),\qquad
               J=\sum_{i=0}^{b-1}2^{-i-1} A_i .
\]
Indeed, sum the congruences for $B_i$ with weights $2^{-i-1}$ and cancel the intermediate $B_i$. Taking $K_2=5\delta T+J+2^{-b-1}(B_0+B_b)$ gives the required bounds. The rank of $J$ is at most $bs$ and its values on unit powers are at most $4\lambda$.\qed
\end{proof}

%% file: implementation.tex
\section{Arithmetic and uniform cost bounds}\label{app:bits}

\paragraph{Coordinates.}
With $\theta=\zeta_M+\zeta_M^{-1}$, the quadratic equation of $\zeta_M$ gives $R=\Z[\theta]\oplus\zeta_M\Z[\theta]$, and hence $\OO=\Z[\theta]$. The elements $1,\zeta_M^i+\zeta_M^{-i}$ for $1\le i<N$ are triangular with diagonal one in the power basis of $\theta$, by the two-term recurrence for the cosines. They have house at most two. The embedding matrix has determinant of absolute value at least one by the discriminant formula, so its inverse has entries of polynomial bit size in the sense of absolute value at most $2^{\poly(n)}$. The trace covolume satisfies $N^{-1/2}\le c_E\le2$ by the determinant and the column lengths. The ordinary codifferent of $E$ lies in that of $K$ by relative trace. The latter is $\Phi_M'(\zeta_M)^{-1}R$ by the power-basis dual formula. Differentiating $X^M-1$ shows that $\Phi_M'(\zeta_M)$ divides $M$. Since $\OO^\sharp$ is $N$ times the ordinary codifferent of $E$, $M\OO^\sharp\subseteq\OO$.

Arithmetic in $K$ uses reduction modulo $\Phi_M$, obtainable by exact polynomial division from $X^M-1$ and its factors at proper divisors. Subfields specified by automorphisms are computed by rational fixed spaces and integer kernels. We use polynomial-time integer normal forms~\cite{KB}. To split off a fractional ideal, project to a nonzero coordinate and compute an integral section commuting with multiplication by the integral basis elements. These are linear integer equations, solvable by projectivity. The section extends over the field and is determined by the image of one field generator of the ideal. Repeating on the kernel gives a pseudo-basis in fixed rank. For powers of a plane with summands $\mathfrak a b_1,\mathfrak b b_2$, the orbit sum of index $i$ has coefficient ideal $\mathfrak a^{m-i}\mathfrak b^i$. Multiplication and Hermite reduction compute these ideals with polynomial bit length. After clearing common denominators, products contain the corresponding products of nonzero rational integers in the factors, bounding the indices. Gram entries are coefficients of $(s^t g t)^m$ in two pairs of indeterminates $s,t$.

\begin{lemma}\label{lem:line}
On any projective line $Y$ over $\OO$ with metric over $E$ we can find a form of scale at most $\poly(n)e^{2\dd Y}$. We can also round to $Y$ with local length error $\poly(n)e^{-\dd Y}$. The expected costs are $\cost(n,\beta)$. If a plane splits integrally into a line and its quotient of degrees at most $b\ge0$, one can round any multiple of its metric to an integral symmetric form with local operator error $\poly(n)e^{2b}$.
\end{lemma}
\begin{proof}
We recall the tensor descent of~\cite[Sec.~19.4]{Anthropic}. Given an integral positive form $\phi\preceq s g_Y$ on $Y$, apply the short dual algorithm of Section~\ref{sec:pre} to $b_0\tau\phi$ on $\OO^\sharp Y$. The resulting independent elements of $Y^\vee$ have local dual lengths at most $12N\sqrt{N b_0 s}$ by the trace comparison. Rounding in this independent set gives local error at most $C\sqrt s$ with $C=6N^2\sqrt{N b_0}$, even if it generates only a sublattice.

Start at $Y\pow t$ with $t$ the first power of two at least $N$. On its module dual use LLL~\cite{LLL} in the average dual metric. Its normalized covolume is $c_E e^{t\dd Y}$. The square of the resulting nonzero functional is positive at every place and bounded by $2^{O(N)}e^{2t\dd Y}$ times the metric, by the LLL bound and the factor $\sqrt N$ from average to local length. Suppose the corresponding multiplier at level $2i$ is $s=C_i e^{4i\dd Y}$. Functionals on $Y\pow{2i}$ are bilinear forms on $Y\pow i$. Round a multiple between $2C\sqrt s$ and $4C\sqrt s$ of the latter metric using the preceding paragraph. The result is positive with multiplier at most $5C\sqrt{C_i} e^{2i\dd Y}$. Repeated square roots cost at most $(5C)^2 2^{O(N/t)}$ in the final factor. On a line the form can serve as its own majorizer. Applying this result to $Y^\vee$ gives rounding to $Y$.

For the plane write $S$ for the line and $Q$ for the quotient. In orthogonal coordinates an integral lift of $z\in Q$ has the form $(Tz,z)$ for an $E$-linear $T$. Round in the order $S^\vee\otimes S^\vee$, $S^\vee\otimes Q^\vee$, $Q^\vee\otimes Q^\vee$, imposing symmetry. In passing from the integral splitting to orthogonal coordinates, each block equals its integral-coordinate block plus a correction determined by preceding blocks. Subtract the known correction from the center before rounding. Each local error in orthogonal coordinates is at most $\poly(n)e^{2b}$ by line rounding. This also bounds the operator error up to a factor two.\qed
\end{proof}

\paragraph{Exterior coordinates and comparisons.}
An input rational Gram matrix has eigenvalues in $[2^{-P},2^P]$ for an effectively computable polynomial $P$ in its dimension and bit length, by bounding its determinant and largest eigenvalue. The induced estimate on exterior powers shows that a primitive integer sublattice with covolume at most $2^L$ has maximal minors at most $2^{L+dP}$ in ambient dimension $d$. In particular, nonzero integer exterior vectors bound degrees above, and the endpoint chord bounds vertex degrees below. This gives the polynomial search range of Lemma~\ref{lem:value} and the minor bound of Proposition~\ref{prop:full}. A rational basis with an identity pivot block consists of ratios of such minors. Saturation by integer kernels gives a bounded encoding independently of how the subspace was obtained.

Degrees may be compared through
\[
       \exp(2[F:\Q]\dd W)=\covol(\OO_F)^{2\rk W}/\covol(W)^2\in\Q_{>0}.
\]
The hull, cutoff and ratio tests clear denominators with polynomially bounded integer exponents. No numerical separation between slopes is required. Real-place positive semidefiniteness over $E$ is equivalent to positive semidefiniteness of the rational trace form, since the realification is an orthogonal direct sum. The same observation checks inequalities between quadratic forms. Plane replies can always be written using polynomially many bits. For a line use the exterior bound, and for the integral form use~\eqref{eq:plane} in the supplied coordinates and invert the embedding matrix.

\paragraph{Classical block reduction.}
For completeness we give the block estimate used in Theorem~\ref{thm:form}. We only require vectors within a factor two of shortest in dimensions $b<4k$. These take $2^{O(b)}\poly(\beta)$ deterministic time by Micciancio and Voulgaris~\cite{STOC:MicVou10}. For a rational Gram input one may approximate a Cholesky factor by a rational matrix with singular distortion between $3/4$ and $5/4$, and clear a common scalar denominator. The eigenvalue bound gives polynomial precision, and a shortest vector for this basis is within the stated factor for the original form. Divide out any common factor of the coordinates to obtain a primitive vector.

Partition a basis into blocks of ranks in $[k,2k)$ by merging a final short block into its predecessor. Maintain the primitive prefix lattices at block boundaries. Let $b_i$ be the covolume to the reciprocal rank of the $i$-th projected block. In each adjacent pair of ranks $u,v$, take a primitive short vector of the pair in the projected lattice, project it out and repeat for $u$ steps. Write $D_j$ for the remaining covolume at dimension $j$. By Minkowski's theorem,
\[
 D_{j-1}\ge D_j^{1-1/j}/(2\sqrt{4k}).
\]
Dividing logarithms by $j-1$ and summing, the primitive rank-$u$ prefix thus obtained has volume at most
\[
 (2\sqrt{4k})^u(b_i^u b_{i+1}^v)^{u/(u+v)}
\]
since $v\sum_{j=v}^{u+v-1}1/j\le u$. If this volume is at most $b_i^u/2$, replace the intermediate boundary by its inverse image and restart the scan. Only one prefix volume changes and it halves. Initial upper and uniform lower volume bounds by exterior coordinates imply polynomially many changes. Store primitive prefixes afresh using these bounds. The same pair estimate at any earlier stopping point bounds all temporary prefix volumes, so projected Gram matrices and lifts retain polynomial size by normal forms and rational elimination.

At termination $b_i/b_{i+1}\le(4\sqrt{4k})^{(u+v)/v}\le(4\sqrt{4k})^3$. The weighted geometric mean is the normalized covolume of the input. Since there are at most $n/k$ blocks, a short vector of the first block gives the claimed factor $\exp(O((n/k)\log(2k)))$.

\paragraph{Retaining forms and rounding centers.}
Here we detail why polynomially many changes of coordinates and rounding calls in the tensor construction do not iterate a polynomial bit bound. We may inflate any scale used in an upper bound by a fixed constant, absorbed in the specified powers of $p$. The explicit schedules use rational powers $X^m$ and rational multipliers, with dyadic ceilings for square roots, so all logarithmic sizes are polynomial in $D,n,\beta,\log A$. Always form the orbit bases and $T_i$ directly from $V$. The induced metrics and their inverses have norms at most $2^P$ in the fixed field bases for a polynomial $P$ in these parameters. This follows by the tensor bound, or by clearing the denominators of determinants and using their nonzero absolute norms. The same argument applies to the determinant lines.

For a positive majorizer of scale $s$ on $L_i$, equation~\eqref{eq:resolution} gives $\tr(T_i^{-1}G)\le(i+1)s$. Hence the integral form below it has bounded archimedean entries. Its entries in the field basis lie in known inverse products of coefficient ideals. Clearing their denominators and inverting the embedding matrix bounds their written lengths by a fixed polynomial in the original parameters. The norm of the nonzero determinant then gives $\phi\succeq2^{-P'}T_i$ at all places for another such polynomial $P'$. For example, clear the common denominator, bound all conjugates of the determinant except one by the entry bound and use the integral norm lower bound at the remaining place. To store the majorizer, approximate $2G$ over $E$ to operator error at most $2^{-P'-1}$ relative to $T_i$. This keeps the relative trace at most one and costs a scale factor at most three. Reserve this factor when choosing $C$ in Lemma~\ref{lem:ops}. The starting majorizers on $L_1,L_2$ can be used exactly. The integral part of the final form can always be tested directly. This gives a uniform size bound for the data passed between tensor degrees.

Within a degree, the linear maps of polarization, component extraction and projection have fixed rational matrices of polynomial bit length in the orbit bases, by binomial expansion and triangular elimination. Use a fixed linear section for the doubled integral lift in Lemma~\ref{lem:binary}. During interval rounding, the difference of the rounded component from its center has bounded values on unit powers. Equation~\eqref{eq:resolution} bounds its coordinates in absolute value by $2^{\poly(D,n,\beta,\log A)}$. Each residual center is obtained by a fixed linear operation on the previous one plus a fixed linear image of this error. Thus the logarithm of its magnitude increases by at most a fixed polynomial per index. For denominators, the rounded components belong to fixed fractional modules. The exact residual update uses the previous center and these integral outputs, so a common denominator grows by at most a fixed multiplier of polynomial bit length per index. The same reasoning applies to the recurrence in Lemma~\ref{lem:compress}, where the signed functionals are put on a fixed dyadic coefficient grid before squaring. All other exact matrix inversions and products within the step occur at bounded nesting depth. In particular, $\xi$ is drawn only after the metric in~\eqref{eq:exception} has been assembled, and its sampler output has polynomial bit length. The shear truncation ensures that these lengths never enter a recursive request.

For numerical tests, embedding values can be computed to $t$ bits in polynomial time in $n,t$ and the input lengths by evaluating powers of $\zeta_M$. To approximate a prescribed list at real places by one element of $E$, invert the embedding matrix and round its coordinates on a dyadic grid. The bounds on this inverse and on the Gram matrices ensure polynomial precision for any requested absolute error $2^{-\poly(D,n,\beta,\log A)}$. Local matrix square roots for sign sampling may use triangular factorization, whose positive pivots have the same type of lower bound by principal minors. The tests on nets use a finer fixed factor, for example $9/8$, and evaluate with additive error below one sixteenth of the target bound. Accept only when the resulting upper bound proves the required inequality, allowing a factor two between the probabilistic estimate and acceptance threshold. The use of constants with slack leaves the success estimates unchanged. No test depends on the exact sign of a vanishing numerically evaluated expression.

%% file: separation.tex
\section{Separation of the RLWE errors}\label{app:rlwe}

Following the ideal grouping in~\cite[Sec.~12]{Anthropic}, we refine Kim's separation estimate~\cite[Lem.~20]{Kim} by choosing the Gaussian width parameter from the root discriminant and retaining the dimension in the probability bound.

\begin{lemma}[Separation in a random graph lattice]\label{lem:separation}
Let $\Delta=|\operatorname{disc}F|^{1/d}$, let $D\ge\Delta$, and let $q$ be a prime with $q\ge\max\{4D^2,d+1\}$. For uniform $A\in\OO_F/q\OO_F$ put
\[
 \Lambda_A=\{(x,y)\in\OO_F^2:y\equiv Ax\bmod q\}.
\]
For every $\gamma>1$, the probability that some nonzero $\OO_F$-submodule $Y\subseteq\Lambda_A$ has $\nu(Y)\le\sqrt q/\gamma$ is at most $(9/4)(2e+1)\gamma^{-d}$.
\end{lemma}
\begin{proof}
Scale the average norm by $1/c_F$. Then $\OO_F$ has covolume one, $\nu(Y)$ is covolume to the reciprocal integer rank, and the squared norm is $\sum_\sigma|\sigma(x)|^2/\Delta$. The inclusion $M\mathfrak D^{-1}\subseteq\OO_F$ from Appendix~\ref{app:bits} gives $\Delta\le M$.

\paragraph{Gaussian mass of an ideal.}
For an integral ideal $\mathfrak a$ put $\alpha=(\Nm\mathfrak a)^{1/d}$. The norm inequality for nonzero elements gives minimum at least $\sqrt{d/\Delta}\,\alpha$. Its Euclidean dual is $\Delta\overline{\mathfrak D^{-1}\mathfrak a^{-1}}$. Indeed the scaled trace pairing is $\Tr_{F/\Q}(\bar x y)/\Delta$. Since $\Nm(\mathfrak D^{-1}\mathfrak a^{-1})=\Delta^{-d}\alpha^{-d}$, the same norm inequality gives dual minimum at least $\sqrt{d/\Delta}/\alpha$.

Put $T=\sqrt D$ and write $\rho_s$ for the sum of $\exp(-\pi\norm y^2/s^2)$ over a lattice. Whenever its minimum is at least $s\sqrt d$, packing into shells bounds the nonzero mass by
\[
 \sum_{j\ge1}(2j+3)^d e^{-\pi d j^2}
 \le\sum_{j\ge1}(2j+3)e^{-\pi j^2}<1/2.
\]
Thus $\rho_{\alpha/T}(\mathfrak a)$ and $\rho_{1/(\alpha T)}(\mathfrak a^*)$ are at most $3/2$. The mass increases with $s$, and its ratio to $s^d$ decreases by Poisson summation. Since the covolume of $\mathfrak a$ is $\alpha^d$, applying these facts to the ideal and its dual gives
\[
 \rho_s(\mathfrak a)\le\tfrac32\min\{\max(1,Ts/\alpha)^d,\max(T,s/\alpha)^d\}.
\]

\paragraph{Expected mass of the graph lattice.}
For fixed $x$, $Ax$ is uniform in $\mathfrak a/q\OO_F$ with $\mathfrak a=x\OO_F+q\OO_F$. Group by this ideal and extend the sum over $x$ in each group to all of $\mathfrak a$. At $s=\sqrt q$ this gives
\[
 \mathbb E_A\rho_s(\Lambda_A)
 \le\sum_{\mathfrak a\mid q\OO_F}(\alpha/q)^d\rho_s(\mathfrak a)^2.
\]
After removing the factor $9/4$, a summand with $\alpha\le s/T$ is at most $1/\Nm\mathfrak a$, and one with $\alpha\ge sT$ is at most $1/\Nm(q\mathfrak a^{-1})$. In the middle range, multiply the two ideal-mass bounds to obtain $(T^2/s)^d\le2^{-d}$. If $q\OO_F=\prod_i\pp_i^{e_i}$, then $\sum_i e_i\le d$ and $\prod_i(e_i+1)\le2^d$, including when $q$ ramifies. Also
\[
 \sum_{\mathfrak a\mid q\OO_F}\frac1{\Nm\mathfrak a}
 \le\prod_i(1-1/\Nm\pp_i)^{-1}
 \le(1-1/q)^{-d}\le e.
\]
The last inequality uses $q\ge d+1$. The two extreme ranges and the middle range therefore give $\mathbb E_A\rho_s(\Lambda_A)\le(9/4)(2e+1)$.

\paragraph{Separation.}
A nonzero module sublattice $Y$ has integer rank $j\ge d$. If $\nu(Y)\le s/\gamma$, Poisson summation in its span gives $\rho_s(\Lambda_A)\ge\rho_s(Y)\ge(s/\nu(Y))^j\ge\gamma^d$. Markov's inequality proves the claim, with the same normalization on both copies of $\OO_F$.\qed
\end{proof}